\documentclass[11pt,reqno]{amsart}
\usepackage{tikz}
\usepackage{kiwi}
\RequirePackage[unicode,bookmarksnumbered,pdfdisplaydoctitle,
  colorlinks,allcolors=kiwilink]{hyperref}
\newcommand{\kiwititle}[2]{\title[#1]{#2}\hypersetup{pdftitle={#2}}}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\declaration}[1]{\par\addvspace{\smallskipamount}%
  \noindent\textit{#1.}\enspace\ignorespaces}
\newcommand{\provenance}{\declaration{Provenance and use of AI}}
\newcommand{\funding}{\Needspace{3\baselineskip}\declaration{Funding and competing interests}}
\newcommand{\doiref}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\kiwirunningheads

\DeclareMathOperator{\parent}{par}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\ind}{\mathbf 1}

\kiwititle{Increasing subsequences of centered walks}{Sharp logarithmic powers for increasing subsequences of centered random walks}
\kiwiauthor
\date{January 2, 2027}
\subjclass[2020]{Primary 60G50; Secondary 60F15, 60J65, 05A05}
\keywords{Random walk, increasing subsequence, occupation time, excursion tree, Skorokhod embedding}

\begin{document}
\begin{abstract}
Let $L_n$ denote the length of a longest weakly increasing subsequence
of the first $n$ positions of a centered real random walk with finite
positive variance. In answer to a question of Angel, Balka and Peres,
we show that $\E L_n\ll\sqrt n(\log n)^{3/2}$. This order is sharp
for walks on discrete subgroups of $\R$. If a convolution power of
the increment law has a nonzero absolutely continuous component,
the order is $\sqrt n(\log n)^{3/4}$. This disproves a conjecture of
Mendon\c ca. We obtain the corresponding almost sure logarithmic
exponents. For a residual set of centered laws on $[-1,1]$, almost surely
the walk has no ties and realizes every exponent in $[0,3/2]$
along a subsequence. The proofs compare monotone occupation at successive
spatial scales and transfer selected upcrossings of a simple walk
through a Brownian embedding.
\end{abstract}
\maketitle

\section{Introduction}

How many observations of a random walk can one retain, in their original
order, so that the retained heights never decrease? When the observed
heights themselves are independent with a common continuous law, their
ranks are a uniform permutation. In that case the answer divided by
$\sqrt n$ tends in probability to two \cite{LS,VK}. The fluctuations have
scale $n^{1/6}$ \cite{BDJ}. See \cite{AD} for a survey of this classical
problem. When the \emph{increments} are independent, the positions have
a persistent spatial order. A simple symmetric walk, for example,
typically offers many returns to a single height, and all these returns
can be retained. To improve on the order $\sqrt n$ one has to exploit many
heights without spending the same stretch of time twice.

Angel, Balka and Peres \cite[Corollary 1.2 and Theorem 2]{ABP} proved
a general upper bound of $n^{1/2+o(1)}$ for the expected length under
the hypotheses below, and a lower bound of order $\sqrt n\log n$ for
the simple symmetric walk. They asked in \cite[Question 5.1]{ABP}
whether an upper bound $\sqrt n(\log n)^\alpha$ holds with probability
tending to one for some constant $\alpha$. Mendon\c ca \cite{Mend}
conjectured a common logarithmic correction for finite-variance walks.
We find that a simple walk and a Gaussian walk have different powers of
the logarithm, despite their identical diffusive limits.

\subsection{The two orders}
Throughout, $X_1,X_2,\ldots$ are independent with common law $\mu$ on
$\R$, $\E X_1=0$ and $0<\sigma^2=\E X_1^2<\infty$.
For $S_0=0$ and $S_t=\sum_{i=1}^tX_i$, let
\[
 L_n=\max\{k:0\le i_1<\cdots<i_k<n,\ S_{i_1}\le\cdots\le S_{i_k}\}.
\]
We write $L_n^{<}$ for the strict version. The \emph{lattice hypothesis}
is $\mu(h\Z)=1$ for some $h>0$. We call $\mu$ \emph{spread out} if
$\mu^{*m}$ has a nonzero absolutely continuous component for some $m\ge1$.
For $n\ge2$ write $a_n(\theta)=\sqrt n(\log n)^\theta$. Logarithms are natural.
The constants implicit in $\ll$, $\gg$ and $\asymp$ may depend on $\mu$.

\begin{theorem}\label{main}
For every centered increment law of finite positive variance,
\begin{equation}\label{universal}
 \E L_n\ll a_n(3/2).
\end{equation}
Suppose in addition that the lattice hypothesis holds, in which case
$\theta=3/2$, or that $\mu$ is spread out, in which case $\theta=3/4$.
Then
\begin{enumerate}
\item $\E L_n\asymp a_n(\theta)$,
\item both $L_n/a_n(\theta)$ and $a_n(\theta)/L_n$ are tight for $n\ge2$,
\item almost surely,
\[
 \lim_{n\to\infty}\frac{\log(L_n/\sqrt n)}{\log\log n}=\theta .
\]
\end{enumerate}
\end{theorem}

In particular Markov's inequality gives an affirmative answer to
Question 5.1 for every $\alpha>3/2$. For the simple walk the probability
of the proposed upper bound tends to zero if $\alpha<3/2$.

\begin{remark}[The role of ties]\label{ties}
Angel, Balka and Peres \cite[\S3]{ABP} observed that their construction
uses repeated values and depends on a common lattice through zero.
Indeed the strict length in the lattice case is bounded by one plus
the range divided by $h$, so Doob's inequality gives
$\E L_n^{<}=O(\sqrt n)$. The condition on the subgroup is essential,
as Theorem~\ref{osc}(b) will show. At the opposite extreme, if $\mu$
has no atoms, neither does any convolution power. Taking a countable
union over pairs of times shows that $L_n^{<}=L_n$ for every $n$
almost surely. A spread-out law can have atoms, for instance when
a simple step is replaced with small positive probability by a
Gaussian step.
\end{remark}

\subsection{Continuous increments}
Numerical experiments with a centered uniform law, a Laplace law
and a Gaussian law led Mendon\c ca \cite[Table 2 and (10)]{Mend} to
propose the asymptotic
\[
 b_n=e^{-1}\sqrt n\log n+\tfrac12\sqrt n
\]
for finite-variance increments. The discrepancy for each of the
three examples grows without bound on a multiplicative scale.

\begin{corollary}\label{continuous}
For centered Gaussian, uniform and Laplace increments of positive
variance, $\E L_n^{<}\asymp a_n(3/4)$ and $L_n^{<}/b_n\to0$
almost surely and in $L^1$.
\end{corollary}

The ratio $\E L_n/(\sqrt n\log n)$ decays with order $(\log n)^{-1/4}$
for the three continuous laws and grows with order $(\log n)^{1/2}$
for the simple walk. Both changes are slow. Increasing $n$ from $10^4$
to $10^8$ multiplies the first correction by $2^{-1/4}$ and the second
by $\sqrt2$. Unknown multiplicative constants and lower order terms
complicate the interpretation of fits over finite ranges. For continuous
finite-variance increments, the fits in \cite{Mend,MSH} have leading
term proportional to $\sqrt n\log n$. Mendon\c ca and Freire
\cite[\S\S3 and~7]{MF} and Mendon\c ca \cite[\S II.B]{Drift}
asked whether the logarithmic factor for continuous laws could
be an artifact of discretization in the simulations. For integer increments, Mendon\c ca and Freire
\cite[Table~3 and \S4.3.1]{MF} fitted $\sqrt n(a+b\log n)$ to the
simple walk and to the heavy-tailed walks with tail index at least two.
For the simple walk they found $a<0$, and the ratio of the simulated mean to
$\sqrt n\log n$ was still increasing over the observed range.
See also \cite{BSH} for simulations of rare events.

\subsection{Beyond the two classes}
Does the absence of ties alone imply exponent $3/4$? For $n\ge3$
write $A_n(x)=\log(x/\sqrt n)/\log\log n$. The next theorem gives
laws for which even the existence of an exponent fails.

\begin{theorem}\label{osc}
The full interval $[0,3/2]$ occurs in both settings below, for weak and for strict increase.
\begin{enumerate}
\renewcommand{\labelenumi}{\textup{(\alph{enumi})}}
\item In the space of centered probability laws on $[-1,1]$ with
the weak topology there is a dense $G_\delta$ set on which every
convolution power is atomless and singular. For each law in this set, the subsequential limit set of $A_n(L_n)$ is almost surely
$[0,3/2]$. The same interval is the limit set of $A_n(\E L_n)$.
\item For a dense $G_\delta$ set of irrational parameters $p$ in
$(0,1)$, both limit-set conclusions hold for the increment law of
$\operatorname{Bernoulli}(p)-p$.
\end{enumerate}
\end{theorem}

In part (b) the support is contained in the coset $\Z-p$, and
$S_j-S_i\in\Z-(j-i)p$ excludes ties for $j>i$. Thus a lattice
coset cannot replace the subgroup in Theorem~\ref{main}.
Figure~\ref{fig:tilts} illustrates how the same path can approximate
either extreme. Under a small increase in each increment all ties
are resolved upwards. Under a small decrease they are resolved
downwards. The argument in Section~\ref{oscillations} achieves both
effects at arbitrarily late finite times while preserving centering.
\begin{figure}[tbp]
\centering
\begin{tikzpicture}[x=4.45mm,y=6.9mm,font=\footnotesize]
\foreach \sgn/\offset/\titletext/\len in {1/0/{S_t+t/16}/8,-1/15/{S_t-t/16}/4}{
  \begin{scope}[xshift=\offset*4.45mm]
    \node[anchor=south] at (5.5,4.1) {$\titletext\qquad \text{length }\len$};
    \foreach \y in {0,...,3}{
       \draw[black!14] (-0.35,\y)--(11.35,\y);
       \node[left,black!75] at (-0.35,\y){$\y$};
    }
    \foreach \t in {0,2,4,6,8,10}{
       \node[below,black!75] at (\t,-.68){$\t$};
    }
    \draw[black!50] (0,-.60)--(11,-.60) node[right] {$t$};
    \foreach \i/\y in {0/0,1/1,2/0,3/1,4/0,5/1,6/2,7/1,8/2,9/1,10/2,11/3}{
      \coordinate (P\i) at (\i,{\y+\sgn*\i/16});
    }
    \draw[line width=.6pt,black!48]
     (P0)--(P1)--(P2)--(P3)--(P4)--(P5)--(P6)--(P7)--(P8)--(P9)--(P10)--(P11);
    \foreach \i in {0,...,11} \draw[black!60,fill=white] (P\i) circle (1.45pt);
    \ifnum\sgn=1
      \draw[kiwilink,dashed,line width=.9pt] (P0)--(P2)--(P4)--(P5)--(P7)--(P9)--(P10)--(P11);
      \foreach \i in {0,2,4,5,7,9,10,11} \fill[kiwilink] (P\i) circle (2.1pt);
    \else
      \draw[kiwilink,dashed,line width=.9pt] (P0)--(P5)--(P10)--(P11);
      \foreach \i in {0,5,10,11} \fill[kiwilink] (P\i) circle (2.1pt);
    \fi
  \end{scope}
}
\end{tikzpicture}
\caption{Resolving ties in a twelve-position walk. Each panel shows the same
integer path with a different linear tilt. The filled points mark a longest
increasing subsequence. Both tilts preserve every strict comparison of the
original heights. The positive tilt admits repeated heights in time order,
whereas the negative tilt permits at most one point per original height.}
\label{fig:tilts}
\end{figure}

\subsection{Related results}
Shmalo \cite[Theorem 1 and Corollary 2]{Shmalo} also answers
Question 5.1. For martingale differences with uniformly bounded
conditional second moments and uniformly positive lower bounds on
the conditional first absolute moments, the bound there has the form
\[
 \PP\big(L_n>C\sqrt{nu}\log^3(2+n/u)\big)\le e^{-u},\qquad u\ge1.
\]
It gives a mean bound of order at most $\sqrt n\log^3 n$ and the
high-probability conclusion for $\alpha>3$. Our result for independent
identically distributed increments sharpens the mean exponent to $3/2$
in general and to $3/4$ in the spread-out case. We do not obtain the
martingale generality or the full tail estimate above.
Shmalo also studies the sharpness of the Gaussian tail in the
independent case and gives an explicit bound for the simple
walk \cite[Corollary 3(b) and Theorem 4]{Shmalo}.

For i.i.d. increments Shmalo's compensator \cite[(14)]{Shmalo}
reduces to $K(x)=\E|x+X_1|-|x|$, the drift of absolute distance
used in Section~\ref{occupation}. Both arguments compare monotone
targets at dyadic scales. Shmalo controls the variance at each scale
in terms of the maximum occupation of a strip along a monotone
boundary~\cite[Lemma~12]{Shmalo}. In our proof, concavity limits
the cost of describing how the occupation score changes when
a spatial block splits in two (Lemma~\ref{concavity}).

The statements of Theorems~\ref{main} and~\ref{osc} and their proof
notes appeared as research drafts in the public repository on
12 December 2026. Zenodo registered version~2.0.0 of the archive
\cite{ArchiveTwo} that day at 22:33 UTC. The present paper reworks
those arguments. Zenodo registered Shmalo's preprint~\cite{Shmalo}
on 22 December at 23:03 UTC and lists 23 December as its publication date.

Theorem~\ref{main} answers Problems 1 and 3 of
\cite[\S7]{Shmalo} in the negative. For the simple walk the mean
grows faster than $\sqrt n\log n$. For the Gaussian walk it grows more
slowly. Thus the lower bound of that order fails to extend to all
centered walks with independent identically distributed increments
of finite positive variance.

The moment hypothesis matters even at the level of powers of $n$.
Pemantle and Peres \cite[Theorem 6.1]{PP} exhibited symmetric
stable walks whose expected length grows faster than $n^{1/2+\eta}$
for some $\eta>0$. Their ultra-fat-tailed model on a non-Archimedean
ordered group has also been studied numerically \cite{Fat}.
There is also a continuum counterpart to the power $1/2$. The
restriction results of Balka and Peres \cite{BP} and Angel, Balka,
M\'ath\'e and Peres \cite{ABMP} bound the dimension of sets on which a
Brownian path can be monotone. Those results do not distinguish the
two logarithmic corrections. We restrict attention to one dimension
and zero drift. For the planar question see
\cite[Theorem 3 and Question 5.2]{ABP}. Mendon\c ca~\cite{Drift}
studies the effects of drift numerically for Gaussian walks.

\subsection{How the powers arise}
The spatial range is of order $\sqrt n$ in probability. If we could
collect $\rho$ observations per unit of height across this range,
our subsequence would have length of order $\sqrt n\,\rho$. This suggests
maximizing an occupation score over all schedules, where a schedule
visits the unit cells in increasing order and decides how much time to
spend in each. We smooth the indicator of a visit by the expected
change in distance from a level. The advantage of this smoothing is
that differences between scores at two levels are martingale sums up
to a controlled endpoint error.

Suppose we split a spatial block into halves and reallocate time
between them. We measure the imbalance $R$ in units of score per unit
width. A target moving at constant speed in the smoothed occupation
time traces nearly the same path before and after the split, except
for a discrepancy proportional to this imbalance.
Heuristically, there are $H/b$ blocks of width $b$ and the comparison has variance of order $bHR$. If a bounded number of bits per block suffices to describe the comparison, a union bound suggests a fluctuation of order
$\sqrt{bHR\cdot H/b}=H\sqrt R$, or $\sqrt R$ per unit width.
In the same comparison
a concave function of the score loses order $R^2/\rho$ near the
typical value $\rho$. Balancing the two quantities gives
$R=\rho^{2/3}$ and a gain of order $\rho^{1/3}$ per scale. The
difficult part is to make the accounting uniform over schedules
chosen after seeing the walk. Once this is done,
$\rho\ll (\log n)\rho^{1/3}$ yields $\rho\ll(\log n)^{3/2}$.

With a bounded density, splitting each cell into $s$ subintervals
cuts the chance of hitting a prescribed one by a factor of order $s$.
There are now $s$ times as many targets. Balancing the resulting
hit budget $\rho/s$ per cell with $s$ gives $s\asymp(\log n)^{3/4}$.
A classification by the last absolutely continuous step gives the same
estimate for a mixture.

For the lower bound we begin with a simple walk. Its positive excursions
form a forest of ordered trees. At each scale we inspect some trees
to choose how many to reserve for later heights. Our rule increases
the two-thirds power of the number of roots per generation by an amount
proportional to the number of logarithmic scales traversed. Iteration
leaves $M\asymp(\log n)^{3/2}$ selected upcrossings per height on average.

To transfer this selection, we observe a single Brownian path on two
time scales. Exits at spacing $r$ give the simple walk, and randomized
exits reproduce the desired observation law. On a lattice, repeated
crossings can all target the same height and $r$ stays fixed. For
bounded densities we need $M$ ordered targets per height. A crossing
of width $r$ has a positive chance to hit a given interval of length
comparable to $1/r$ among its observations. Fitting $M$ such intervals
inside a width of order $r$ requires $r$ of order $\sqrt M$, leaving
only order $\sqrt n/r$ heights. This gives the second exponent.
A backward count of visits near extrema controls long observation
gaps using only the second moment.

\subsection{Organization and notation}
Sections~\ref{occupation} and~\ref{universalproof} prove
\eqref{universal}. Section~\ref{fine} treats spread-out upper bounds.
Sections~\ref{forest} and~\ref{sampling} give the selection and transfer,
respectively. Section~\ref{finish} concludes the proof of the two orders,
and Section~\ref{oscillations} treats oscillation.
We write $\E_t$ and $\PP_t$ for conditional expectation and probability
given the information through time $t$ in the process under discussion.
Formal counterparts of Theorems~\ref{main} and~\ref{osc} and Corollary~\ref{continuous}
are described at the end of the paper.

The table collects the notation used
in the dyadic comparisons of Section~\ref{universalproof} and
the main scales for the subsequent proofs.

\begin{center}\small
\renewcommand{\arraystretch}{1.16}
\begin{tabular}{@{}ll@{}}
$H,\rho$ & spatial width and bound on mean occupation per unit width\\
$R,\kappa$ & initial precision $\rho^{2/3}$ and gain scale $\rho^{1/3}$\\
$\Lambda,\ell,\Lambda_w$ & $\log n$, $\log(2\rho)$ and $\log w$, respectively\\
$b,N$ & block width and number $H/b$ of blocks at a level\\
$\parent(B),I_B$ & parent of block $B$ and time assigned to $B$\\
$D_B$ & clock mass of $I_B$ per unit width of $B$\\
$\delta,C_*$ & precision and fixed factor in the mark spacing $C_*b\delta$\\
$J_B^\delta,C_B$ & cut at precision $\delta$ and correction at precision one\\
$T_P^\delta$ & comparison of parent $P$ with its two children\\
$e_B,E_m$ & concavity loss and its mean at level $m$\\
$A_m$ & discounted sum of normalized losses, plus one\\
$s_k$ & number of subintervals of one cell in mixture class $k$\\
$w,M$ & forest depth and target root density $(\log w)^{3/2}$\\
$r,n_*$ & Brownian crossing width and number of skeleton steps
\end{tabular}
\end{center}
\section{The occupation functional}\label{occupation}
A nondecreasing subsequence tells us in which order to visit the cells
of a spatial grid. We relax this constraint in two ways. We allow any
monotone choice of cell at each time, including times omitted from the
subsequence, and we replace a visit by a score that decays away from
the cell. The score will be the drift of a distance function.

\subsection{The clock associated to a spatial interval}
Write $\Lambda=\log n$ and assume throughout that $n$ is sufficiently large.
Put $K(x)=\E|x+X_1|-|x|$. By rescaling the increments once, we may
assume $\inf_{[-2,2]}K>0$, since the original $K$ is continuous and
$K(0)>0$. For $x\ge0$ one has $K(x)=2\E(-X_1-x)_+$ and
$K(-x)=2\E(X_1-x)_+$. Thus $K$ is nonnegative, bounded, and $O(1/|x|)$
away from zero. Summing the arithmetic progression for each fixed step
and using the second moment gives $\sup_x\sum_{i\in\Z}K(x-i)<\infty$.

\begin{definition}[Clocks and schedules]\label{schedule}
For a block $B=[a,a+b]$ of $b$ unit cells with integer endpoints define
\[
 \mathsf p_B(x)=\frac{1}{2b}\sum_{i=a}^{a+b-1}\big[K(x-i)+K(x-i-1)\big],
 \qquad \mathsf p_B(I)=\sum_{t\in I}\mathsf p_B(S_t).
\]
Here $I$ denotes a time interval in $\{0,\dots,n-1\}$. Call $\mathsf p_B(S_t)$
the \emph{clock increment} and $\mathsf p_B(I)$ its \emph{mass}. For a positive
integer $H$, a \emph{schedule} is a nondecreasing sequence of integers
$(z_t)_{0\le t<n}$ with $z_{n-1}-z_0<H$. Its targets are the cells
$[z_t,z_t+1]$. Its score and the optimum are
\[
  F(z)=\sum_{t<n}\mathsf p_{[z_t,z_t+1]}(S_t),
  \qquad F_H=\max_z F(z).
\]
\end{definition}
For a fixed path and width the maximum exists, since the score tends
to zero as the initial cell tends to either infinity, and the constant
sequence $z_t=0$ has score at least $\mathsf p_{[0,1]}(0)>0$. Time intervals
$[s,t)$ include the integer $s$ and exclude $t$. A spatial block
$[a,a+b]$ indexes the cells with left endpoints $a,\ldots,a+b-1$.
Thus each target belongs to exactly one block of a partition.

\begin{lemma}[Ordered clocks]\label{ordered}
For ordered, disjoint time intervals $I_i$ and a nondecreasing
list $B_i$ of blocks in a common partition of an interval of
width $H$, repetitions allowed, $\sum_i\mathsf p_{B_i}(I_i)\le F_H$.
\end{lemma}
\begin{proof}
We sample a uniform cell in each distinct block, using the same
choice at each occurrence of that block. Filling the time gaps
monotonically gives a schedule. Its expected contribution from the
specified intervals is exactly the sum on the left.
\end{proof}

\begin{lemma}[From subsequences to schedules]\label{range}
Let $H$ be the least power of two at least
$2\max_{0\le t\le n}|S_t|+\sqrt n+4$. Then
$\E H\ll\sqrt n$ and $L_n\ll F_H$.
Except on an event of probability $O(n^{-3})$, all $|S_t|\le n^2/100$,
$H\le n^2/4$ and every maximizing schedule lies in $[-n^2,n^2]$.
\end{lemma}
\begin{proof}
Doob's $L^2$ inequality gives $\E \max_{t\le n}|S_t|^2\ll n$,
hence the bounds on $H$ and on the walk. The integer parts of the
heights in a weakly increasing subsequence extend by repetition to
a schedule. Its score is bounded below by the length times
$\inf_{[-2,2]}K$. Finally, on the stated range event, if any target
is outside $[-n^2,n^2]$, every target is at distance at least $n^2/2$
from every position. The total score would be $O(1/n)$, less than
the contribution of the initial observation to the constant schedule
at zero.
\end{proof}

\subsection{Distances as martingale differences}
For an integer $i$ define
\[
 Z_{i,t+1}=K(S_t-i)-\big(|S_{t+1}-i|-|S_t-i|\big).
\]
These variables have conditional mean zero. We define $Z_{x,t+1}$
by linear interpolation between consecutive integer targets, and
$Z_{B,t+1}$ by the same endpoint averaging as for $\mathsf p_B$.
We suppress the time index when summing over observation times.

\begin{lemma}[Two fixed targets]\label{fixed}
Suppose $G$ is a block of width $b$ and $A,B$ are subblocks.
For every time interval $I$,
\[
 \mathsf p_A(I)-\mathsf p_B(I)=\sum_{t\in I}(Z_A-Z_B)+O(b).
\]
For any two targets $x,y$ in $G$, including averages over targets,
\begin{equation}\label{basevar}
 |Z_x-Z_y|\le Cb,\qquad
 \E_t (Z_x-Z_y)^2\le Cb\mathsf p_G(S_t).
\end{equation}
For two interpolated targets at separation $\eta\le1$ one may
instead bound the variance by $C\eta^2$ times the sum of the unit
clocks of the cells between them, including the endpoint cells.
\end{lemma}
\begin{proof}
For fixed integer targets $i,j$ the difference between the potentials
$|S_t-i|$ and $|S_t-j|$ is bounded by $b$ at both ends of $I$.
Summing the increments and averaging proves the first assertion.

The absolute change in that difference is twice the length $\omega_t$ of
the overlap between the step segment and the segment joining $i,j$.
Consequently the centered change has magnitude at most $4b$ and
conditional variance at most $4\E_t \omega_t^2$. If $S_t\in G$, then
$\E_t \omega_t^2\le\sigma^2$ and an integer of $G$ within unit distance
of $S_t$ gives $b\mathsf p_G(S_t)\gg1$. If $S_t$ is to the left of $G$, let
$d_i=i-S_t$ for each integer $i\in G$. We have
\[
 \omega_t^2\le C\sum_{i\in G\cap\Z}(X_{t+1}-d_i)_+ .
\]
Indeed the portion inside $G$ has length at least $\omega_t$. The
arithmetic progression of overshoots starting at the left endpoint
dominates the integral $\int_0^{\omega_t}(\omega_t-u)\,du$. Taking expectation
now gives \eqref{basevar} by the formula for $K$. Reflection handles
a start to the right of $G$ and Jensen's inequality handles averages.

Within one unit cell the interpolated difference is $\eta$ times
the difference at its endpoints. When $x,y$ straddle an integer, we
split at that integer and use $(u+v)^2\le2u^2+2v^2$.
\end{proof}

\subsection{Coded rules and the union bound}

The schedule which maximizes the score can depend on the entire
path. To use martingale concentration we first prove estimates
simultaneously for a family of predictable processes. We will then
show, deterministically, how to describe the comparisons used by
that schedule with short binary strings.

\begin{definition}[Coded rules]\label{rules}
Fix a finite set $\Theta_n$ of at most $n^{C_0}$ parameters and an
integer $K_0$ independent of $n$. A decoder is a sequence of maps
\[
 (\vartheta,\gamma,S_0,\ldots,S_t)
   \longmapsto ((c_{t,i},y_{t,i}))_{i=1}^{K_0},\qquad 0\le t<n,
\]
measurable in the history. Here $\vartheta\in\Theta_n$, $\gamma$
is a finite binary string, $c_{t,i}$ is a real coefficient and
$y_{t,i}$ is a real target or a block with integer endpoints.
Unused coefficients are zero. A string outside the specified
code gives only zeros. For a fixed parameter and string the
\emph{rule} has increments, sum and variance sum
\[
 Y_{t+1}=\sum_{i=1}^{K_0} c_{t,i} Z_{y_{t,i},t+1},\qquad
 \mathcal M=\sum_{t<n}Y_{t+1},\qquad V=\sum_{t<n}\E_t Y_{t+1}^2.
\]
In particular the inputs $\vartheta,\gamma$ are held fixed in
each conditional expectation.
\end{definition}

\begin{lemma}[Simultaneous concentration]\label{concentration}
Fix the decoder in Definition~\ref{rules}. Its countable family
has at most $n^{C_0}2^l$ rules of length $l$. For each rule let
$b_0\ge 1$ be a deterministic bound on its increments and $V$ its
conditional variance sum. Suppose a fixed polynomial in $n$ bounds
both quantities for every rule. With probability at least
$1-O(n^{-12})$, every rule of every length $l$ satisfies
\begin{equation}\label{mart}
 |\mathcal M|\le C\big(\sqrt{(V+1)\Upsilon}+b_0 \Upsilon\big),\qquad \Upsilon=C'(l+\Lambda).
\end{equation}
Here $\Lambda=\log n$ and the constants may depend on the polynomial bounds.
\end{lemma}
\begin{proof}
We give the exponential argument for this form of Freedman's
inequality \cite[Theorem 1.6]{Freedman}.
For a conditionally centered increment $Z$ and $|\lambda| b_0\le1$,
expansion of the exponential gives
$\E_t e^{\lambda Z}\le \exp(\lambda^2\E_t Z^2)$.
Iterated conditioning gives $\E e^{\lambda\mathcal M-\lambda^2 V}\le1$.
For each dyadic $v$ we apply Markov's inequality with both signs of
$\lambda$, of magnitude $\min(1/b_0,\sqrt{\Upsilon/v})$. On
$v/2<V+1\le v$ the probability of violating \eqref{mart} is
at most $2e^{-\Upsilon}$ for sufficiently large $C$. The union bound costs
$O(\log n)$ choices of $v$, at most $n^{C_0}$ parameter values and
$2^l$ strings of each length. Taking $C'$ large makes their sum
$O(n^{-12})$.
\end{proof}
The parameter specifies which comparison to perform, the spatial
origin, widths, levels and precisions. We allow differences of
two comparisons by encoding both strings, prefixing the first by
its length in unary. For each fixed input we process observations
in order and stop at time $n$, even if a prescribed threshold is
never reached. A check that fails during this process sets all
subsequent coefficients to zero.

In the applications below each comparison is a bounded sum of
differences of targets within a common block of width at most $n^2$,
with coefficients bounded by two. The decoder enforces these
restrictions at each time. Lemma~\ref{fixed} then gives polynomial
bounds on the increments and on $V$. We will give the sharper
bounds for the particular strings we use. Once the simultaneous
event holds, a string may be chosen \emph{retrospectively}, as a
function of the whole path. We always evaluate $V$ for the
resulting fixed string. It need not be the conditional variance
sum of a process with a path-dependent choice of string.

\section{The universal upper bound}\label{universalproof}

\begin{proposition}\label{clock}
Except on a set of probability $O(n^{-3})$,
$H\le n^2/4$ and $F_H\ll H \Lambda^{3/2}$.
\end{proposition}
This will give~\eqref{universal}.

We use two kinds of interval. A spatial block specifies which
clock to use. Its associated time interval specifies when the schedule
calls for that clock. A comparison between a parent and its children
will include a correction for the motion of the target inside each
block. The corrections cancel when we sum over levels. To estimate a
corrected comparison we approximate its time intervals by successive
cuts at prescribed clock masses. The key point is that we pay to
describe \emph{changes} in the mass per unit width. A concave function
of that same quantity pays for the descriptions.

\subsection{The initial estimate}
From now on we work on the events of Lemmas~\ref{range} and
\ref{concentration}. We take a maximizing schedule and bisect the
root block $[z_0,z_0+H]$ recursively down to unit cells. The time
interval $I_B$ of a node $B$ consists of all times assigned to cells
in $B$. Even when $I_B$ is empty its endpoints are specified by the
numbers of schedule entries preceding the two boundaries of $B$.
Thus the child intervals partition their parent's interval in order.
We call $D_B=\mathsf p_B(I_B)/|B|$ the occupation per unit width in $B$.
By Lemma~\ref{ordered}, its mean at each level is at most
$\rho_*=F_H/H$, with equality at the unit level. The root has
$D_B=O(n/H^2)=O(1)$ by the summability of $K$.

\begin{lemma}\label{initial}
At every width $b<H$, with $P=\parent(B)$ the parent of $B$,
\[
 H^{-1}\sum_{|B|=b}|\mathsf p_B(I_B)-\mathsf p_P(I_B)|
 \ll \sqrt{(1+\rho_*)\Lambda}+\Lambda .
\]
In particular $\rho_*\ll \Lambda^3$.
\end{lemma}
\begin{proof}
For every deterministic interval $I$, Lemma~\ref{concentration} and Lemma~\ref{fixed} give
\begin{equation}\label{individual}
 |\mathsf p_B(I)-\mathsf p_P(I)|\ll\sqrt{b\mathsf p_P(I)\Lambda}+b\Lambda .
\end{equation}
Indeed, every pair of endpoints can be specified in $O(\Lambda)$ bits,
and the telescoping error is $O(b)$. We can now use $I=I_B$.
Summing by Cauchy--Schwarz and Lemma~\ref{ordered} gives the
displayed bound. At each split the mean occupation changes by at
most this amount, so
$\rho_*\ll 1+\Lambda(\sqrt{(1+\rho_*)\Lambda}+\Lambda)$, proving the claim.
\end{proof}
The loss in \eqref{individual} comes from specifying the endpoints
separately. The following comparisons use relative positions on a
clock, and later encode differences of counts from one scale to
the next.
We choose a dyadic $\rho$ with $\rho_*\le\rho<2\rho_*$.
We need only treat $\rho\ge \Lambda^{3/2}$. Set
\begin{equation*}
 R=\rho^{2/3},\quad \kappa=\rho^{1/3},\quad \ell=\log(2\rho),\quad B_0=\sqrt\rho\,\ell^4 .
\end{equation*}
For every fixed $C$, $B_0 \ell^C=o(R)$. We use only the precisions
$R,R/2,\ldots$ down to 1, replacing the last value by 1. This list
and the dyadic choices of $\rho$ fit in the parameter family of
Lemma~\ref{concentration}.

\subsection{Uniform clock comparisons}
Instead of sending two time indices per interval, we record how
much of a clock to skip and how much to retain. The estimate
below is uniform over the intervals in each such comparison.

\begin{lemma}[Lists of clock comparisons]\label{uniform}
At width $b$, let $N=H/b\ge \Lambda^4$ and let $q$ be a dyadic
integer with $1\le q\le\min(b,2\rho)$. Index the width-$b$
blocks by $1,\ldots,N$ in spatial order. At each index provide
$Cq$ slots, each with a prescribed set of at most $\rho^{O(1)}$
triples $(A,B,G)$ of blocks satisfying
\[
 A,B\subseteq G,\qquad |G|\le Cb,\qquad
 \min(|A|,|B|)\ge cb/q .
\]
These sets are fixed by the decoder parameters. A list consists
of a choice of occupied slots, with a triple and a time interval
$I$ in each. In slot order, first by index and then within each
index, the intervals are disjoint and ordered in time, and the
$G$'s are nondecreasing members of a common partition of the root,
with repetitions allowed. Simultaneously for all such lists,
\begin{equation}\label{occ1}
 \sum_{\text{occupied slots}}|\mathsf p_A(I)-\mathsf p_B(I)|\le CH(\sqrt{q\rho \ell}+q\ell).
\end{equation}
If $N<\Lambda^4$ and $q=1$, the right side may be replaced by
$CH(\sqrt{\rho \Lambda}+\Lambda)$.
\end{lemma}
\begin{proof}
The last case follows from the proof of \eqref{individual}
applied to clocks in $G$. For the first case we read one list in order.
A pointer records the next time available, initially zero.
At an occupied slot we partition the time from the pointer into bins
of $G$-clock mass $b/q$, closing each bin as soon as its mass
reaches that threshold. Since the increments are bounded and
$b/q\ge1$, each complete bin has mass $O(b/q)$.

The code records a count of bins to skip, followed by a count of
complete bins to keep. To encode $I$ we take all complete bins
contained in it and advance the pointer to the end of the last
one. If none fit we use two zeros and keep the old pointer.
At either end we omit at most one incomplete portion of a bin,
at a cost of $O(b)$ since both clocks are bounded by $Cq\mathsf p_G$.
For fixed counts the decision to use time $t$ depends only on
bins completed by boundary $t$ and hence on the history available then.
The code includes the clock choices and a sign per occupied
slot. We choose that sign to make the retained clock difference
nonnegative, then use Lemma~\ref{fixed} to pass to martingale sums.

By Lemma~\ref{ordered} the number of skipped and kept bins is
$O(F_H q/b)=O(Nq\rho)$. Padding with zeros for unused
slots, we have $\nu=O(Nq)$ counts whose sum is at most
$\nu'=O(Nq\rho)$. We take a deterministic upper bound $\nu'$
computed from $H,\rho,q,b$, so the decoder knows it before
reading the counts. The number of such vectors is
$\binom{\nu'+\nu}{\nu}\le [e(1+\nu'/\nu)]^\nu$ by adding one slack variable.
Recording the vector by its index and including occupancy, signs
and clock choices costs $O(Nq\ell)$ bits. The fixed-target
telescoping error over the list is $O(Nqb)$. By \eqref{basevar}
the variance sum is $O(bF_H)$ and the increments are $O(b)$.
Substitution in \eqref{mart}, with $\Upsilon=O(Nq\ell)$,
gives \eqref{occ1}.
\end{proof}
A bounded number of lists changes only the constant.
In particular we can maximize over subintervals of given disjoint
intervals when applying Lemma~\ref{uniform}. This will control the
error in measuring elapsed time with two different clocks.

\begin{lemma}[Moving targets]\label{mov}
Suppose $N\ge \Lambda^4$. On ordered disjoint time intervals $I_i'$ take
two nondecreasing interpolated targets in the corresponding
width-$b$ block $B_i$, at separation at most $bd_i$ with
$0\le d_i\le1$. The sum of the pointwise conditional variance
functions of their differences, evaluated along the path, is at most
\begin{equation}
 Cb\sum_i d_i \mathsf p_{B_i}(I_i') + CbH B_0 .                            \label{occ2}
\end{equation}
This holds for any subset of the blocks and a bounded number of
intervals per block.
\end{lemma}
\begin{proof}
In each block let $q$ be the largest dyadic at most $\min(b,\rho,1/d_i)$, ignoring
zero differences. The first target partitions the common time
interval according to which of the $q$ equal spatial subblocks it
occupies. We assign a boundary to the subblock on its right, except
at the right endpoint of $B_i$. Both targets are in the corresponding enlarged subblock
(obtained by adding three subblocks on either side and clipping to $B_i$). The variance bound
there is $C(b/q)\mathsf p_{\mathrm{enlarged}}$. If $q=b$ we can multiply by
$\min(1,(bd_i)^2)$ by the interpolation estimate of Lemma~\ref{fixed}. We apply \eqref{occ1} for each
$q$ to replace these clocks by $\mathsf p_{B_i}$ with the same coefficient.
Indeed the $G$'s are the $B_i$'s, each repeated at most $q$ times
per interval, and the spatial subblocks determine the triples.
The absolute error is bounded by $CbH(\sqrt{\rho \ell/q}+\ell)$ per $q$. The coefficient on the main term
is $\le Cb(d_i+1/\rho)$ also when $q=b$, since then
$\min(1,(bd_i)^2)\le bd_i$. Summing gives \eqref{occ2} by Lemma~\ref{ordered}.
\end{proof}

\subsection{Canonical cuts}
The next construction makes comparisons at different precisions use
the same time coordinate. Each clock is run from time zero,
independently of the subset of nodes we later choose to describe.

\begin{definition}\label{canonical}
For a nonroot node $B$ of width $b$ with parent $\parent(B)$ define
$Q_B(t)=\mathsf p_{\parent(B)}([0,t))$. For precision $\delta$ in our list, the marks
are zero and the first integer boundaries $t\le n$ with
$Q_B(t)\ge jC_*b\delta$ for $j=1,2,\ldots$, whenever attained.
We fix $C_*$ larger than twice the uniform upper bound for a
one-step increment plus two. This makes the marks
distinct. The \emph{canonical cut} $J_B^\delta$ is $[u,v)$ between the first and last
marks in the closure of $I_B$. It is empty if there are fewer
than two marks. If $v$ is $h$ mark spacings beyond $u$, the
moving target for $B=[a,a+b]$ on this cut is
\[
  x_B^\delta(t)=a+b\min\left(1,\frac{Q_B(t)-Q_B(u)}{hC_*b\delta}\right).
\]
\end{definition}

\begin{figure}[tb]
\centering
\begin{tikzpicture}[x=0.78cm,y=0.65cm,font=\footnotesize]
\draw[->] (0,-.55)--(12.4,-.55) node[right] {time};
\foreach \x/\y/\n/\lab in
{0/12/3/{I_P},0/7/2/{I_{B_1}},7/12/2/{I_{B_2}},0/2/1/{I_1},2/7/1/{I_2},7/10/1/{I_3},10/12/1/{I_4}}{
 \draw (\x,\n) rectangle (\y,\n+0.76);
 \node at ({(\x+\y)/2},\n+0.38) {$\lab$};}
\draw[thick,kiwilink] (.4,.45)--(6.6,.45);
\foreach \x in {0.4,2,3.8,5.1,6.6,9,10.3,11.8}
 \draw[kiwilink] (\x,.25)--(\x,.65);
\node[below] at (3.5,.3){$J^\delta_{B_1}$};
\draw[densely dashed] (7,2)--(7,0);
\end{tikzpicture}
\caption{A parent $P$, two child blocks $B_1,B_2$ and four
grandchildren in spatial order. The horizontal lengths show the time
spent in the blocks. Ticks mark equal thresholds in the clock of $P$.
Their spacings in observation time can vary. The bold interval
is the cut retained for the first child.}
\label{cutsfig}
\end{figure}

Figure~\ref{cutsfig} shows one split. At a nonroot node $B$ we use
the correction
\begin{equation*}
 C_B=\sum_{J_B^1}(Z_{x_B^1}-Z_B).
\end{equation*}
For each nonroot parent $P$ of width $b$ we define
\begin{equation*}
 T_P^\delta=\sum_{B:\ \parent(B)=P}\sum_{J_B^\delta}(Z_{x_B^\delta}-Z_P)
              -\sum_{J_P^\delta}(Z_{x_P^\delta}-Z_P) .
\end{equation*}
All terms use the observation index $t$ in the indicated interval.
Once the mark counts are fixed, the target can be evaluated before the
increment at $t+1$ is known.

\begin{lemma}[Cut errors and cancellation]\label{cuterror}
At a node $B$ of width $b$ the omitted mass satisfies
\begin{equation}
 \mathsf p_{\parent(B)}(I_B\setminus J_B^\delta)\le Cb\delta .                              \label{occ3}
\end{equation}
For a nonroot parent $P$ of width $b$, now with children of
width $b/2$, we have
\begin{equation}
 \sum_{B:\ \parent(B)=P}\big[\mathsf p_B(I_B)-\mathsf p_P(I_B)+C_B\big]-C_P
                  =T_P^1+O(b).                                     \label{occ4}
\end{equation}
\end{lemma}
\begin{proof}
Each unretained end has mass at most one threshold plus one
increment of overshoot. This includes the case of fewer than two
marks. The denominator of a nonempty cut differs from the mass on
$I_B$ by $O(b\delta)$ as well. At precision one we may therefore replace
$I_B$ by $J_B^1$ in the child-parent difference of clocks with
cost $O(b)$ since $\mathsf p_B\le2\mathsf p_P$ for a child of $P$. On the cut,
Lemma~\ref{fixed} replaces the clock difference by $Z_B-Z_P$ at
the same cost. Adding $C_B$ leaves precisely $Z_{x_B^1}-Z_P$.
Subtracting the parent correction proves \eqref{occ4}.
\end{proof}

\begin{lemma}[Variance of a split and of a refinement]\label{splitvar}
Let the parent width be $b$, $N=H/b\ge \Lambda^{12}$ and
$\Delta_P=\max_{\parent(B)=P}|D_B-D_P|$. For any set $\mathcal S$ of
parents and weights $|w_P|\le2$, the realized variance sums of
rules encoding the comparisons satisfy
\begin{equation}
\begin{aligned}
 V(\textstyle\sum_{\mathcal S}w_P T_P^R)
 &\le C bH\left[B_0+N^{-1}\sum_{P\in\mathcal S}(\Delta_P+R)\right],\\
 V(\textstyle\sum_{\mathcal S}w_P (T_P^\delta-T_P^s))
 &\le C bH(B_0+\delta),\qquad 1\le s\le \delta\le R .                         \end{aligned}\label{occ5}
\end{equation}
\end{lemma}
\begin{proof}
We first compare a parent and its two children at $\delta=R$.
The symmetric difference of the parent cut and the union of
the child cuts has mass $O(b\delta)$ under the clock of $P$,
by \eqref{occ3} and $\mathsf p_P\le2\mathsf p_{\parent(P)}$. On this part
\eqref{basevar} gives variance $O(b^2\delta)$ per parent. On the
overlap the common $Z_P$ cancels. We now compare the two
moving targets by measuring both in the clock of $P$.

Write $m_P=\mathsf p_P(I_P)$ and let $v(t)$ be the mass in $I_P$
strictly before $t$ under this clock. Define
\[
 \xi_P=\sup_{I\subset I_P}|\mathsf p_P(I)-\mathsf p_{\parent(P)}(I)|
       +\sum_{\parent(B)=P}|\mathsf p_B(I_B)-\mathsf p_P(I_B)| ,
\]
where the supremum is over intervals. Lemma~\ref{uniform} at $q=1$
gives $\sum_P\xi_P\ll HB_0$. If $m_P=0$ the variance is zero
by \eqref{basevar}, so suppose $m_P>0$. We claim that the
fractions of the parent width traversed by the parent and child
targets differ from $v(t)/m_P$ by at most
\begin{equation}\label{fractions}
 C\frac{b\delta+\xi_P}{m_P}
 \quad\text{and}\quad
 C\frac{b\delta+\xi_P+b\Delta_P}{m_P},
\end{equation}
respectively.

For the parent, the numerator in Definition~\ref{canonical} differs
from $v(t)$ by $O(b\delta+\xi_P)$, and the denominator differs from
$m_P$ by the same amount. If a fraction $f$ is clipped to $[0,1]$,
changing its denominator from $m'$ to $m_P$ in the product $fm'$
costs at most $|m'-m_P|$. Clipping here costs at most one clock
increment. This proves the first estimate without a lower bound on
the denominator.

For a child $B$, the mass $\mathsf p_P(I_B)$ differs from $m_P/2$ by
at most $\xi_P+b\Delta_P/2$. Let $i$ be zero for the first child
and one for the second, and $f$ the fraction of the child traversed.
The fraction in parent units is $(i+f)/2$. The elapsed mass
before the child's interval differs from $i m_P/2$ by at most
$\xi_P+b\Delta_P/2$. Within the child the numerator uses the
parent clock itself, with $O(b\delta)$ lost at the left endpoint.
Its denominator is $m_P/2+O(b\delta+\xi_P+b\Delta_P)$. Adding
the errors gives the second estimate of \eqref{fractions}.

For each $i=0,1$ separately, we take $I_P'$ to be the intersection
of the parent cut with the cut of its $i$th child. These are ordered
disjoint intervals across parents. Both targets are nondecreasing
in $P$, and \eqref{fractions} bounds their separation by $b d_P$ with
\[
 d_P=\min\{1,C(b\delta+\xi_P+b\Delta_P)/m_P\}.
\]
In Lemma~\ref{mov} the factor $\mathsf p_P(I_P')\le m_P$ cancels
the denominator. Summing the two bounds and accounting for
$|w_P|\le2$ gives a variance of at most
\[
 CbHB_0+Cb\sum_{P\in\mathcal S}(b\delta+\xi_P+b\Delta_P).
\]
Together with the symmetric difference estimate this proves the
first line of \eqref{occ5}.

For the second line we compare two cuts of the \emph{same} node
$B$, first for all parents and then for all children. Write
$a=|B|\in\{b,b/2\}$ and $m'=\mathsf p_{\parent(B)}(I_B)$.
On the overlap the fixed reference term cancels, leaving the
two moving targets. Both use the same parent clock, so the
first estimate in \eqref{fractions} applies to each with no
clock error. Their separation in units of $a$ is at most
$\min\{1,Ca\delta/m'\}$ when $m'>0$. Multiplying by the
$B$-clock mass of the overlap gives at most $Ca\delta$,
since $\mathsf p_B\le 2\mathsf p_{\parent(B)}$. The case $m'=0$
has no cut. At each width Lemma~\ref{mov} therefore costs
$O(aH(B_0+\delta))$ in variance.

Off the overlap the fixed reference is $Z_P$ in both sums
defining $T_P$. By \eqref{occ3} the symmetric difference has
$P$-clock mass $O(b\delta)$ for each child and also for $P$
itself, since $\mathsf p_P\le2\mathsf p_{\parent(P)}$.
Equation~\eqref{basevar} bounds this contribution by $O(b^2\delta)$
per parent. At each observation only a bounded number of terms
are present, so Cauchy--Schwarz combines their variance bounds
at constant cost.
\end{proof}

\subsection{Concavity and the cost of describing cuts}

The concave function we use and its derivative are
\begin{equation*}
 \Psi(x)=x+\rho\log(1+x/\rho),\qquad w(x)=\Psi'(x)=1+(1+x/\rho)^{-1}.
\end{equation*}
We write $e_B=\Psi(y)+w(y)(x-y)-\Psi(x)$ for $x=D_B$, $y=D_{\parent(B)}$. Write $E_m$ for
the mean of $e_B$ over nodes at level $m$ (the root is level zero).

\begin{lemma}[Concavity loss]\label{concavity}
For every parent-child pair,
\begin{equation}
 e_B\ge\frac{(x-y)^2}{2\rho(1+\max(x,y)/\rho)^2},\qquad
 x|w(x)-w(y)|^2\le C e_B .                                         \label{occ6}
\end{equation}
Averaging at level $m\ge1$ gives
\begin{equation}
 \operatorname{mean}_{B\text{ at }m} (|x-y|/R)^{2/3}
       \le C(E_m/\kappa)^{1/3}.                                      \label{occ7}
\end{equation}
\end{lemma}
\begin{proof}
The first inequality follows by bounding $-\Psi''$ from below
between $x$ and $y$. For the second set $z=(\rho+x)/(\rho+y)$.
Then
\[
 e_B=\rho(z-1-\log z)\ge \rho (z-1)^2/(2\max(1,z)).
\]
Since $w(x)-w(y)=(1-z)\rho/(\rho+x)$ and
$\rho+x\ge\rho\max(1,z)$ this gives the desired bound.
For \eqref{occ7} we write the left summand as the product of
$[(x-y)^2/(\rho(1+\max(x,y)/\rho)^2)]^{1/3}$ and
$\rho^{1/3}R^{-2/3}(1+\max(x,y)/\rho)^{2/3}$,
then apply H\"older with exponents $3$ and $3/2$. The means
of $x$ and $y$ are at most $\rho$ by Lemma~\ref{ordered}.
\end{proof}

We next encode the moving-target rules. The coarser nodes help
predict the occupation at finer nodes. We allow losses at earlier
levels, discounted by their distance from the level of interest.
For comparison of parents at level $m$ with children at $m+1$ put
\begin{equation*}
 A_m=1+\sum_{j=1}^{m+1} 2^{-(m+1-j)/2} E_j/\kappa .
\end{equation*}
Here $N=2^m\ge\Lambda^{12}$. We write $\bar D_B$ for
$D_B$ rounded down to a multiple of $R$. In particular we use the weights $\bar w_P=w(\bar D_P)$.

\subsection{Coding a sparse set of comparisons}
A set of $pN$ parents may have widely separated members. To move
from one member to the next we will keep track of the intervening
blocks at a coarser scale. Adjacent blocks must have comparable
widths because their clocks will be used in succession.

\begin{lemma}[Partition around a selected set]\label{adapt}
Choose $pN\ge1$ nodes at level $m$. Let the marked nodes be
either those nodes or all their children. There is a dyadic
partition of the root having every marked node as a leaf,
with adjacent widths in ratio at most two. The tree of the
partition has at most $C\min(2^j,pN)$ nodes at level $j$ and its
total node count $L$ satisfies
\[
 pN\le L\le CNp(1+\log(1/p)).
\]
\end{lemma}
\begin{proof}
At every level strictly above the marks we split their ancestors
and the immediate neighbors of those ancestors. A neighbor of a
node has as parent either the same parent or an immediate neighbor
of it. Thus the parent of any node to be split was itself split
one level earlier, and the construction reaches all the prescribed
nodes. The unsplit nodes, or leaves, give the desired partition.

Consider a leaf at level $j$ next to a deeper leaf. The adjacent
level-$j$ node on that side must have been split. If the deeper
leaf were at level $j+2$ or below, the level-$(j+1)$ node against
the common boundary would also have been split. Its neighbor
across the boundary is at most two positions from an ancestor
of a mark at level $j+1$. The parents of two nodes at most two
positions apart are at most one position apart. This would force
our level-$j$ leaf to have been split.

Each level has at most three splits per mark. Counting their
children gives the level bound. Summing $2^j$ up to
$\log_2(pN)$ and $O(pN)$ over the remaining levels proves the
upper bound on $L$. The marked leaves give the lower bound.
\end{proof}

We describe how to read the cuts for one such partition in
spatial order. An unmarked leaf accounts for elapsed time but
contributes no summand. Write $I_B=[l_B,r_B)$ for a leaf $B$
and let $t_B$ be the time reached on entry to $B$, initially
zero. We record two counts of the marks of Definition~\ref{canonical},
computed with the clock of $\parent(B)$ from time zero.
The number $u_B$ counts marks in $[t_B,l_B)$ and $v_B$ counts
marks in $[l_B,r_B]$. If $u_B+v_B>0$, we advance to the last of
these marks. Otherwise we stay at $t_B$. Denote the resulting
time by $t'_B$ and start the next leaf there. Inductively
$t_B\le l_B$ and $t'_B\le r_B$, since successive time intervals
meet at their common boundary.

Given these counts, a decoder skips $u_B$ marks and uses the next
$v_B$ marks, including a mark at $t_B$ in the count if present.
For $v_B\ge2$ the first and last of the $v_B$ marks define
$J_B^\delta$, with $h=v_B-1$ spacings. The target can therefore
be computed as soon as the first of those marks is reached.
If $v_B<2$ the cut is empty. This also handles a mark belonging
to two closed intervals, since the next leaf checks again for a
mark at its entry time. At each time $t$ all these decisions use
only clock values through $t$ and the counts in the string.

\begin{lemma}[Errors in predicting mark counts]\label{residual}
For either partition of Lemma~\ref{adapt} and each precision
$\delta$, the counts just described satisfy
\begin{equation}
 \sum_{\text{leaves }B}
 \left(u_B+|v_B-\lfloor\bar D_B/(C_*\delta)\rfloor|\right)
 \le C\big[L(1+R/\delta)+NR/\delta\big].\label{occ10}
\end{equation}
\end{lemma}
\begin{proof}
Write $s=|B|$ and $P=\parent(B)$. The number of thresholds
crossed between $l_B$ and $r_B$ differs by at most two from
$\mathsf p_P(I_B)/(C_*s\delta)$, allowing for rounding and
a mark at the left endpoint. Since $0\le D_B-\bar D_B<R$,
\[
 |v_B-\lfloor\bar D_B/(C_*\delta)\rfloor|
 \le C(1+R/\delta)
       +C\frac{|\mathsf p_P(I_B)-\mathsf p_B(I_B)|}{s\delta}.
\]

The first leaf has no skipped marks. For any subsequent leaf
let $B^-$ be its predecessor and put $P^-=\parent(B^-)$. The
gap $[t_B,l_B]$ is precisely $[t'_{B^-},r_{B^-}]$.
There is no mark for the predecessor in $(t_B,l_B]$. Indeed it
would have been the last recorded mark or would have preceded
a still later one, in either case forcing $t'_{B^-}>t_B$.
Hence the $P^-$-clock mass of this gap is at most one threshold
plus a bounded increment, which is $O(s\delta)$ by
Lemma~\ref{adapt}. If $u_B>0$ let $t^*$ be the last skipped
mark and $K_B=[t_B,t^*)$. Then
\[
 t_B\le t^*<l_B,\qquad t^*\le t'_B,\qquad
 \mathsf p_P(K_B)\ge (u_B-1)C_*s\delta-O(1).
\]
The last inequality compares the thresholds of the first and
last skipped marks, allowing one overshoot. Consequently
\[
 u_B\le C+C\frac{|\mathsf p_P(K_B)-\mathsf p_{P^-}(K_B)|}{s\delta}.
\]
Using $K_B$ instead of the full gap ensures disjointness even
when several consecutive leaves have no marks. Each $K_B$
is contained in the time traversed while processing its own leaf.

For the first error we apply Lemma~\ref{uniform} at width $s$
with $q=1$ and comparison block $P$. For the second error, the
two parents lie in an interval of length at most $6s$ and have
only a bounded number of possible offsets relative to $B$.
For each fixed pair of offsets we use their convex hull as $G$
and separate the width-$s$ indices by residue modulo eight.
In each list these hulls are disjoint, in order, and extend
to a partition by filling gaps. The hulls need not be dyadic.
Lemma~\ref{uniform} requires only that the comparison blocks $G$
belong in order to one partition, so it applies again. After division by $s\delta$ the two errors
summed over the widths cost at most
\[
 C\delta^{-1}\big(N B_0 + \Lambda^4(\sqrt{\rho\Lambda}+\Lambda)\big)
 \le C N R/\delta.
\]
Here $\sum_s H/s\le4N$, and the terms with $H/s<\Lambda^4$
use the second bound of the lemma. This proves \eqref{occ10}.
\end{proof}

\begin{lemma}[Cost of the cuts]\label{cost}
For a specified realized set of $pN\ge1$ parents, the sum of their $\bar w_P T_P^R$
can be encoded by a predictable rule with at most
\begin{equation}
 C N p(1+\log(1/p))^2(1+\log A_m)                                \label{occ8}
\end{equation}
bits, including the choice of the set. For all parents together the analogous cost at precision $\delta$ is
\begin{equation}
 C N(1+\log A_m+\log(R/\delta)).                                      \label{occ9}
\end{equation}
\end{lemma}
\begin{proof}
We send the set of parents by specifying its size and its rank
among the $\binom{N}{pN}$ sets of that size. This takes
$O(Np(1+\log(1/p)))$ bits. The two partitions in
Lemma~\ref{adapt} are now fixed. We describe each separately.
We record the integer $\bar D_B/R$ on the tree by differences from the parent, with
zero at the root for large $n$. An integer of magnitude $u$ costs $O(1+\log(1+u))$
bits by a signed binary code recording its length in unary. By \eqref{occ7} the sum
of powers $2/3$ of the absolute differences over all nodes recorded is at most
\begin{equation*}
 C\left(L+\sum_{j=1}^{m+1}2^j(E_j/\kappa)^{1/3}\right)
 \le C N A_m^{1/3}.
\end{equation*}
Indeed the summand with $m+1-j=t$ is bounded by $C N 2^{-5t/6} A_m^{1/3}$.
Applying Jensen to the logarithm of one plus the two-thirds powers and using
$L\ge pN$, this part costs $CL(1+\log(1/p)+\log A_m)$ bits.

For each leaf the predicted count
$\lfloor\bar D_B/(C_*\delta)\rfloor$ is already known to the decoder.
We send only the signed residual and the skip count.
By Lemma~\ref{residual} and Jensen's inequality, these integers
cost at most
\[
 CL\left[1+\log\left(1+\frac{R}{\delta}+\frac{NR}{L \delta}\right)\right]
\]
bits. The two ordered readings, for parents and children,
each have at most one active cut at a time. The weights on
marked nodes are known from the parent data. Thus their signed
combination produces exactly the required sum, with a bounded
number of terms at each time as in Definition~\ref{rules}.
Since $pN\le L\le
CNp(1+\log(1/p))$, the sum of all three costs satisfies
\eqref{occ8} when $\delta=R$, and \eqref{occ9} when $p=1$.
\end{proof}

\subsection{The gain from one refinement level}
We now use the two parts of Lemma~\ref{cost} in succession.
The first lets us isolate large imbalances and the second lets
us recover the finest cuts by comparing nearby precisions.

\begin{lemma}[Rounded weights]\label{rounded}
At every level $m$ with $N=2^m\ge \Lambda^{12}$ and parent width at least
two we have
\[
 H^{-1}\left|\sum_P\bar w_P T_P^1\right|\ll \kappa A_m^{1/2}.
\]
\end{lemma}
\begin{proof}
We pay separately for the comparison at precision $R$ and for
refinements down to 1. Large imbalances increase the first
variance bound in Lemma~\ref{splitvar}. To compensate we use
shorter descriptions for sparse subsets in Lemma~\ref{cost}.

For the initial comparison $T_P^R$ we split parents into groups indexed by dyadic
$\lambda\ge1$, according to $\lambda\le 1+\Delta_P/R<2\lambda$. Let $p=p_\lambda$
be the fraction in a nonempty group. By \eqref{occ7},
\begin{equation}
 p_\lambda\le C A_m^{1/3}\lambda^{-2/3}.                            \label{occ11}
\end{equation}
There can be as many as $O(\Lambda)$ groups. To avoid summing the
additive error once per group, we first exclude all parents with $\Delta_P>\rho^{10}$. Their fraction is $O(\rho^{-9})$ by
Lemma~\ref{ordered}, since $\Delta_P\le D_P+\sum_{\parent(B)=P}D_B$
and the mean occupation per unit width at either level is at most
$\rho$. For this entire set we use \eqref{occ8} and the bound
$V\le CbF_H$. Indeed all targets in $T_P^R$ lie in $P$ during
$I_P$, so \eqref{basevar} and Lemma~\ref{ordered} give this
bound after summing over parents. By Lemma~\ref{concentration} their weighted sum divided by $H$ is
\begin{equation*}
 O\big(1+\sqrt{\rho \Lambda/N}+\sqrt{\rho\cdot \rho^{-9} \ell^2(1+\log A_m)}+
                   \rho^{-9}\ell^2(1+\log A_m)\big)=O(1).
\end{equation*}
Here $A_m\ll1+\rho/\kappa$ since $\Psi$ has derivative in $[1,2]$ and the mean of
the densities is at most $\rho$. The remaining $O(\ell)$ groups satisfy
\eqref{occ11}, also after truncation. For each, \eqref{mart}, \eqref{occ5}
and \eqref{occ8} bound the absolute weighted sum divided by $H$ by
\begin{align*}
 &C\left(\sqrt{(B_0+\lambda p R+1)(\Upsilon/N)}+\Upsilon/N\right),\\
 &\Upsilon/N\ll p(1+\log(1/p))^2(1+\log A_m)+\Lambda/N.
\end{align*}
For the $\Lambda/N$ term in $\Upsilon/N$ we use $V\le CbF_H$ in place of~\eqref{occ5}. Its square-root contribution is $O(\sqrt{\rho\Lambda/N})=o(1)$ per group since $N\ge\Lambda^{12}$. The additive terms and
the $B_0+1$ part summed over groups are $o(\kappa)$ since
$\sqrt{B_0}\ell^C=o(\kappa)$ for fixed $C$. The main terms are bounded in sum by
\begin{equation}
 C \kappa(1+\log A_m)^{1/2}
 \sum_{\lambda}\sqrt{\lambda}\,p_\lambda(1+\log(1/p_\lambda))
 \le C \kappa A_m^{1/2}.                                               \label{occ12}
\end{equation}
Indeed $p(1+\log(1/p))\ll p^{7/8}$ and \eqref{occ11} gives a convergent dyadic sum
with exponent $1/2-7/12<0$.

We refine $\delta=R$ by successive halvings until reaching 1, clipping
the last step. We use
\eqref{occ9} on all parents together and compare consecutive rules with the same
weights. By the second line of \eqref{occ5}, the normalized sum of costs is bounded
by
\begin{equation}
 C\sum_{j=0}^{O(\ell)}
 \left[\sqrt{(B_0+R2^{-j}+1)(1+j+\log A_m)}+1+j+\log A_m\right]
 \le C \kappa A_m^{1/2}.                                               \label{occ13}
\end{equation}
In the last inequality we sum the $R2^{-j}$ terms geometrically and absorb
all fixed powers of $\ell$ multiplying $\sqrt{B_0}+1$.
\end{proof}

\subsection{Correcting the weights}
To telescope the weighted comparisons we must first undo the
rounding in $\bar w_P$ and then control the change of weight
between a parent and its children.

\begin{lemma}\label{weights}
At the same levels,
\[
 H^{-1}\sum_P(|T_P^1|+|C_P|)\ll\sqrt{\rho \ell}+\ell .
\]
The bound for $C_P$ holds also at unit width. Moreover
\begin{align*}
 H^{-1}\left|\sum_{B\text{ at }m+1}
 [w(D_B)-w(D_{\parent(B)})]C_B\right|
 &\le E_{m+1}/2+C \ell .
\end{align*}
\end{lemma}
\begin{proof}
All canonical cuts at one level of $N$ nodes, for $\delta=1$, can be specified in
$O(N\ell)$ bits when $N\ge \Lambda^{12}$. Indeed in a scan through all blocks in spatial
order the total number of recorded marks (skipped and kept) is $O(N+F_H/b)$ by
Lemma~\ref{ordered} applied to the successive time intervals
traversed in the scan. Any coefficient of magnitude at most two per node
can be recorded to within $\rho^{-3}$ in $O(\ell)$ bits per node. For a sum of
$T_P^1$ or $C_P$ with coefficients of magnitude at most $u$, the crude variance
bound is $C u^2 bF_H$ and the increment bound $C u b$. In particular the sum of
absolute values divided by $H$ is $\ll\sqrt{\rho \ell}+\ell$, by including signs.
The absolute-value estimate handles all coefficient rounding errors.

For the additional sum
\begin{equation*}
 H^{-1}\sum_{B\text{ at }m+1}[w(D_B)-w(D_{\parent(B)})]C_B
\end{equation*}
we round each coefficient to within $\rho^{-3}$. Its square after
rounding is bounded by twice the original square plus $2\rho^{-6}$.
By \eqref{basevar}, the contribution to variance at $B$ is bounded
by $Cb$ times this bound times $\mathsf p_B(I_B)$, since
$J_B^1\subset I_B$. Writing $\mathsf p_B(I_B)=|B|D_B$ and applying
\eqref{occ6} gives total variance at most
$CbH(E_{m+1}+\rho^{-5})$. Lemma~\ref{concentration} with $O(N\ell)$
bits and the absolute-value bound for the rounding error now give
a normalized cost at most
\begin{equation*}
 C(\sqrt{(1+E_{m+1})\ell}+\ell)\le E_{m+1}/2+C'\ell .\qedhere
\end{equation*}
\end{proof}
By Lemma~\ref{weights} and $|w'|\le1/\rho$, replacing $\bar w_P$
by $w(D_P)$ in Lemma~\ref{rounded} costs at most
$C(R/\rho)(\sqrt{\rho \ell}+\ell)=o(\kappa)$ after normalization.

\begin{proposition}[One-level estimate]\label{level}
For $\Lambda^{12}\le2^m\le H$ define
\begin{equation*}
 U_m=H^{-1}\sum_{P\text{ at }m} (|P|\Psi(D_P)+w(D_P)C_P).
\end{equation*}
Then whenever $\Lambda^{12}\le2^m<H$,
\begin{equation}
 U_{m+1}-U_m+E_{m+1}/2\le C \kappa A_m^{1/2}.\label{occ14}
\end{equation}
\end{proposition}
\begin{proof}
The two child intervals partition the parent's time interval.
The identity defining $e_B$ and \eqref{occ4} therefore give
\begin{align*}
 U_{m+1}-U_m+E_{m+1}
  &=H^{-1}\sum_P w(D_P)T_P^1\\
  &\quad +H^{-1}\sum_{B\text{ at }m+1}
    [w(D_B)-w(D_{\parent(B)})]C_B+O(1).
\end{align*}
The error is bounded since $\sum_P|P|=H$. The corrected form of
Lemma~\ref{rounded} and Lemma~\ref{weights} prove \eqref{occ14}.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{clock}]
Let $m_0$ be the first level with $2^{m_0}\ge \Lambda^{12}$.
Summing the estimate of Lemma~\ref{initial} over the preceding
$O(\log \Lambda)$ levels and using $D_{\mathrm{root}}\ll1$ gives
\begin{equation*}
 U_{m_0}\ll 1+(\sqrt{\rho \Lambda}+\Lambda)\log \Lambda+\sqrt{\rho \ell}+\ell=o(\rho).
\end{equation*}
Here $\Psi(x)\le2x$, and the final two terms control the absolute corrections at
the starting level. The same absolute correction bound at the unit level and
$\Psi(x)\ge x$ give $U_{\log_2 H}\ge \rho/2-o(\rho)$. The early losses in $A_m$
contribute in total at most $O(\rho/\kappa)$ by summing the geometric weights over
$j\le m_0$ and $m\ge m_0$ and using $E_j\ll\rho$. Thus, writing $E=\sum_{m=
m_0}^{\log_2 H-1} E_{m+1}$, summation of \eqref{occ14} and Cauchy--Schwarz give
\begin{equation*}
 \rho+E\ll \kappa\sqrt{\Lambda(\Lambda+E/\kappa+\rho/\kappa)}+o(\rho).
\end{equation*}
We absorb the $o(\rho)$ error and square both sides. Writing $Y=\rho+E$ gives
$Y^2\ll \kappa^2 \Lambda^2+\kappa \Lambda Y$. It follows that $\rho+E\ll \kappa \Lambda$, hence
$\rho\ll \Lambda^{3/2}$.
\end{proof}
By Lemma~\ref{range} and $L_n\le n$ on the exceptional event
this proves the universal mean estimate \eqref{universal}.

\section{The upper bound for spread-out laws}\label{fine}
The preceding argument bounds the number of visits to a monotone
sequence of unit cells. For the improvement here, it matters where
in a cell each visit lands. We first isolate the reduction that
lets us use density estimates even when the law has atoms.

\begin{lemma}[Mixture reduction]\label{mixture}
For a spread-out law one can choose an integer $m\ge1$ so that
\[
  \mu^{*m}=p\nu+q\beta,\qquad 0<p<1,\quad q=1-p,
\]
where $\nu$ has bounded density of bounded support. Both an upper
bound $\E L_n\ll a_n(3/4)$ and a lower bound
$\PP(L_n\ge ca_n(3/4))\ge c$ for all large $n$ transfer from
this new law to the original law, with possibly different constants.
\end{lemma}
\begin{proof}
Truncating a nonzero absolutely continuous component in location
and density and reducing its mass if needed gives $p\nu$. The
walk along each residue class modulo $m$, translated to start at
zero, has this convolution law for its increments. Every
subsequence splits among these classes, so its length is at most
the sum of their optima. In the opposite direction we can retain
only the positions at multiples of $m$. Both conclusions follow
since $m$ is fixed.
\end{proof}

\begin{proposition}\label{fineprop}
For a spread-out law $\E L_n\ll a_n(3/4)$.
\end{proposition}

The proof occupies Sections~\ref{hitprob} and~\ref{quotas}.
By Lemma~\ref{mixture} we now use $\mu=p\nu+q\beta$. We draw the
labels independently with probabilities $p,q$, then sample the steps
independently given their labels. We rescale as in Section~\ref{occupation},
so that $K$ is bounded below on $[-2,2]$.

Put $s_0=(\log n)^{3/4}$, and choose the least $J\ge1$ with $s_0^2q^J\le1$.
We set aside the first $J$ observations. We classify each later
position according to the
last $\nu$ step in the preceding $J$ increments, including the step
that reaches the position. Class $k$ means that the last $k$ labels
are $\nu$ followed by $k-1$ copies of $\beta$, for $1\le k\le J$.
There is one further class of $J$ successive $\beta$ labels.

\subsection{The conditional probability of a hit}\label{hitprob}
For class $k$ we consider each residue modulo $k$ separately.
A trial for position $S_{t+k}$ begins at $t$, when the history of
labels and increments through $S_t$ is available. The next $k$
labels must have the specified pattern, and $S_{t+k}$ must land
in a prescribed subinterval of $[z,z+1)$. Both conditions are
required for a hit. For any one residue the trials are disjoint
in increments.

We split each unit cell into $s_k=\lceil s_0 q^{(k-1)/2}\rceil$ equal bins.
We use left-closed, right-open bins to make their spatial order
unambiguous. For the class without a $\nu$ label we use $J$
residue classes and one bin per cell.

\begin{lemma}\label{hitbudget}
Within one class and residue fix a predictable nondecreasing
choice of target bins inside $H$ consecutive cells. On the event
of Proposition~\ref{clock} the sum $P$ of conditional hit
probabilities is $O(Hs_k)$, with $s_k=1$ for the class without
a $\nu$ label.
\end{lemma}
\begin{proof}
The pattern and displacement have subprobability density
$p q^{k-1}g_k$ where $g_k$ is the density of
$\nu*\beta^{*(k-1)}$. If $a_j$ denotes its essential supremum on
$[-j-2,-j+2]$, then $\sum_j a_j\le C$ uniformly in $k$. Indeed
the same is true for every translate of the density of $\nu$, so
integrate over the other increments. The conditional hit probability
is at most
\[
 \frac{C q^{k-1}}{s_k}\sum_{j\in\Z}a_j K(S_t-z-j)
\]
by taking $j=\lfloor S_t-z\rfloor$. For a predictable nondecreasing
schedule within $H$ consecutive unit cells the sum $P$ of these
conditional probabilities satisfies
\[
 P\le C q^{k-1} F_H/s_k \le C H s_k
\]
on the event of Proposition~\ref{clock}. Indeed each common shift
of the targets is admissible and $K(x-i)\le2\mathsf p_{[i,i+1]}(x)$.

For the remaining class we use $J$ residue classes and one bin per unit.
We replace $a_j$ by $\beta^{*J}([-j-2,-j+2])$ and the leading factor by
$Cq^J$. The sum of these local masses is bounded by five, giving $P\le CH$.
\end{proof}

\subsection{Counting schedules}\label{quotas}
A long subsequence prescribes how many hits to collect in each
bin. For fixed counts the earliest possible choices are predictable.
\begin{proof}[Proof of Proposition~\ref{fineprop}]
For fixed starting cell $z_0$ and width $H$, we order the $H s_k$ bins spatially. A vector of nonnegative quotas defines a predictable strategy.
We aim for the first unfinished bin until its quota is met, then proceed
to the next. If a subsequence realizing the quotas exists, this strategy
completes them by induction on successive hits. For total quota $A H s_k$
with $A$ a large integer there are at most $(e(A+1))^{H s_k}$ vectors.
For each vector the number $Z$ of hits satisfies
$\E\exp(Z-(e-1)P)\le1$ by conditional expectation, stopping the trials
on completion. The probability of any completion with
$P\le A H s_k/(2(e-1))$ is at most
\[
 \exp\big\{H s_k(1+\log(A+1)-A/2)\big\}.
\]
The same proof uses $s_k=1$ for the remaining class.

We take $A$ large enough that Lemma~\ref{hitbudget} supplies this
bound on $P$ and the exponent is negative. The failure probability
is exponentially small in $H$. This permits a union bound over
the $n^{O(1)}$ possible pairs $(z_0,H)$ with $|z_0|\le n^2$
and $\sqrt n\le H\le n^2/4$, and all classes and residues.
By Lemma~\ref{range} these choices cover the realized width
and an interval containing every visited cell on the range event. The count of
hits along any monotone subsequence in the chosen class and residue
must then be below $AHs_k$, as otherwise a prefix gives a vector
of exactly that total. Summing over the classes gives
\[
 L_n\ll J+HJ+H\sum_{k\le J} k s_k\ll Hs_0,
\]
because $\sum kq^{(k-1)/2}<\infty$ and $J^2=O(\log^2 s_0)=o(s_0)$.
The exceptional probability is $O(n^{-3})$, so $\E H\ll\sqrt n$
and $L_n\le n$ conclude the proof.
\end{proof}

\section{Lower bound via the excursion forest}\label{forest}
A simple walk can collect visits to a height by waiting for repeated
excursions. The construction of Angel, Balka and Peres \cite[\S3]{ABP}
uses returns to chosen intermediate heights on a hierarchy of
intervals. Here the number to keep at each height is determined
by the descendants of the excursions. A branch of the forest is
useful either for its current height or for what it can produce
at greater heights. Inspecting some branches will tell us where to
cut the ordered list, leaving the branches used in recursive calls
with their original distributions.

Our aim is to select of order $w(\log w)^{3/2}$ up-steps in expectation
in $O(w^2)$ simple steps. Their starting heights must be nondecreasing,
and we also require a bound of order $(\log w)^{3/2}$ at each height.
These two features allow us to replace up-steps by observations of
a different walk in Section~\ref{sampling}.

\subsection{The allocation problem}
Let $W$ be simple symmetric random walk starting at zero. The first $m$
positive excursions from zero define an ordered forest. Each up-step
from height $j\ge0$ to $j+1$ during these excursions is a vertex of
depth $j$. Its children in chronological order are the up-steps out of
$j+1$ before its matching return. At every visit to the upper endpoint,
a fair coin decides whether to start a child or to return to the parent.
By the strong Markov property these are independent Galton--Watson trees
with offspring probabilities $2^{-\ell-1}$, $\ell\ge0$, traversed in preorder.
For the classical correspondence see Harris \cite{Harris} and
the geometric case in Le Gall \cite[remark after Theorem 1.17]{LeGall}.

\begin{definition}\label{allocation}
A generation interval $[g,g+a)$ consists of the $a$ depths starting
at $g$. An allocation to it is an ordered list of vertices at depth
$g$, together with their descendant trees through $a$ generations.
Selections use only depths strictly below $g+a$ in this numbering.
We require that usable vertices in each allocation precede those of
every later allocation in preorder. The allocation data are the
split decisions, the counts of roots, the indices specifying the
allocated lists within their parent lists and the auxiliary
observations used in those decisions. We call the allocations
\emph{fresh} if, conditional on these data, the allocated trees have
the joint law of independent original trees truncated to the
respective widths.
\end{definition}

The data use relative indices. In particular they do not include
the times in the walk at which a tree finishes, since such a time
could reveal its size.

\begin{lemma}\label{forestlemma}
There are absolute constants $d_0,c>0$ with the following property.
For $w$ a large power of two and $m=\lceil4d_0\rceil w$, put
$M=(\log w)^{3/2}$. The first $w$ generations of the forest can be split into successive
generation intervals, some retained, some discarded. Each retained
interval of width $a$ has an allocated fresh forest of $m'$ roots
at its base with
\[
  \sqrt w/(\log w)^2\le a\le\sqrt w,\qquad cMa\le m'\le4Ma.
\]
Conditional on the data specifying these allocations, the retained
forests are independent with the original law up to these widths. Preorder selections in successive
intervals concatenate in chronological order and $\E\sum m'\ge cMw$.
\end{lemma}
The proof of Lemma~\ref{forestlemma} occupies
Sections~\ref{splits}--\ref{iterate}. The argument for
a single split has two parts. It must leave the allocated forests
fresh and it must increase the expected root density on a typical
child by enough to pay for the variability of that density.

\subsection{The split}\label{splits}
For the duration of a split use $m,w$ for the current number of roots
and width, and write $D=m/w$. We divide the depth interval into $k$
successive segments of $a=w/k$ generations. At the start of segment $i$
let $N_i$ be the active root count. We number these roots from
the \emph{end} of traversal order. The last $b_i$ roots, numbered
$1,\ldots,b_i$, are reserved for later segments. The earlier ones,
numbered $b_i+1,\ldots,N_i$, go to the current segment. Their
descendants precede those of the reserved roots. At the next
segment we use the descendants at distance $a$ of the reserved
roots. This active set is always a suffix, since descendants of
a suffix form a suffix at every subsequent depth.

For each segment we sample an infinite independent row of independent trees
truncated at distance $a$. They are assigned from the end of traversal
order to \emph{all} roots at that depth, leaving unused independent
padding. This samples the original forest correctly since all preceding
rows determine how many trees are needed. Padding can equivalently be
adjoined after observing the forest. Let $Z_{ij}$ count the descendants
at distance $a$ of tree $j$ in row $i$, and put $Y_{ij}=Z_{ij}-1$.

\begin{lemma}[Descendants of a single root]\label{offspring}
For $a\ge1$ we have $\E Y_{ij}=0$, $\E Y_{ij}^2=2a$ and
\begin{equation*}
 \log\E e^{\lambda Y_{ij}}\le C a\lambda^2\quad(|\lambda|\le c/a),
 \qquad \E Y_{ij}^4\le C a^3.
\end{equation*}
\end{lemma}
\begin{proof}
Iterating the offspring generating function $1/(2-z)$ gives
$1-(1-z)/(1+a(1-z))$ after $a$ generations. Hence $Z_{ij}$ is zero
except with probability $1/(1+a)$, when it has a positive geometric
law of mean $1+a$. Differentiation gives the first two moments.
Summation of the geometric series gives
$\E[Y_{ij}^2 e^{c|Y_{ij}|/a}]\le Ca$ for a sufficiently small $c$.
Taylor's formula gives the exponential estimate, and
$u^2\ll e^{c|u|}$ gives the fourth moment.
\end{proof}

\subsection{Nested queries}
For $D=m/w$ sufficiently large, $k$ is the least power of two at
least $D^{2/5}$. We assume $k\mid w$. A function $\phi$ on $[0,1]$
will specify a desired number $m\phi(i/k)$ of reserved roots at the
end of segment $i$. A linear profile would allocate approximately
$m/k$ roots to every segment. We change this profile in favor of
reserving roots with more than the expected number of descendants.

Fix a small absolute $\epsilon>0$ and let $\delta=\epsilon D^{-1/3}$.
Starting with $\phi(x)=1-x$, we update it in rounds of decreasing
lengths $u=16^{-j}$ with $j\ge0$ and $\delta u\ge100/k$. There
are $h\asymp\log D$ rounds. In each round, for each grid interval
$I$ of length $u$, we inspect the following band of tree indices
\begin{equation*}
 i/k\text{ in the middle half of }I,\qquad
 |j'-m\phi(i/k)|\le m\delta u/10
\end{equation*}
and write $Q_I$ for the sum of their $Y_{ij'}$. We add to $\phi$
on $I$ a tent, linear on either side of the midpoint, with height
$\delta u$ there and zero at the ends. The sign of this addition
is positive when $Q_I>0$ and negative otherwise.

\begin{lemma}[Disjoint queries]\label{bands}
No tree is inspected twice. The final profile satisfies
$|\phi'+1|\le2\delta h=o(1)$ away from the breakpoints of the tents and
\begin{equation*}
 \int_0^1 |\phi'(x)+1|^2\,dx=4\delta^2 h.
\end{equation*}
\end{lemma}
\begin{proof}
At each round the slope changes by $\pm2\delta$ almost everywhere.
The derivative of each tent has integral zero on its interval,
and all earlier derivatives are constant there. Squaring and
integrating gives the identity. The same slope bound holds after
each query, so $\phi(x)\asymp1-x$ and all band indices lie between
one and $2m$. Throughout the middle half of a queried interval,
the tent moves the profile by at least $\delta u/2$. All later
tents together can move it back by at most
$\delta u\sum_{\ell\ge1}16^{-\ell}=\delta u/15$.
Since the band half-width is $m\delta u/10$ and later half-widths
are smaller, the queried indices of this band cannot be queried
again. Conditional on the preceding queries each new band thus
has the original product law.
\end{proof}
Numbering segments from $1$ to $k$, we write $\phi_i=\phi(i/k)$ for the final profile, with $\phi_0=1$. The actual allocations follow the recursion
\begin{equation*}
 q_i=\phi_i/\phi_{i-1},\quad N_1=m,\quad b_i=\lfloor q_iN_i\rfloor,\quad
 m_i=N_i-b_i,\quad N_{i+1}=\sum_{j'\le b_i} Z_{ij'} .
\end{equation*}
The split fails if $|N_i-m\phi_{i-1}|>m/(100k)$ for some $i$.
On failure all $m_i$ are set to zero.

\begin{lemma}[Conditional law of the allocation]\label{fresh}
On success the lists allocated by this split are fresh in the
sense of Definition~\ref{allocation}.
\end{lemma}
\begin{proof}
By Lemma~\ref{bands} the final displacement on the middle half
of a queried interval is at least $(1/2-1/15)\delta u$ in the
chosen direction. On success $|b_i-m\phi_i|\le m/(100k)+1$.
If the tent is positive its entire band therefore lies at
$j'\le b_i$. If negative, the band lies at $j'>N_i$, since
$|\phi_i-\phi_{i-1}|\le2/k$ and $\delta u\ge100/k$. Thus no query
uses an entry with $b_i<j'\le N_i$.

For each possible record of the query indices, their revealed
descendant counts and the reserved counts, the recursion checks
this record using only queried entries and reserved entries.
The events that the record occurs and that the split succeeds
are measurable with respect to those entries. Independence of
the remaining entries gives the result. Although a queried index
can be beyond the active suffix, the infinite independent rows
make this inspection legitimate without revealing the number of
descendants of any allocated tree.
\end{proof}

\subsection{Following a uniformly chosen segment}
For the rest of the split let $U$ be uniform on $\{1,\ldots,k\}$,
independent of the trees, and $X=m_U/a$ be the resulting root
density, zero on failure.

\begin{lemma}[Fluctuations of the active counts]\label{fluct}
The probability of failure is at most $D^{-20}$ and on success
$D/2\le X\le2D$. For fixed
$\epsilon$ and all sufficiently large $D$,
\[
 \E (X-D)^2\le C\epsilon^2D^{4/3}h .
\]
\end{lemma}
\begin{proof}
We first analyze a deterministic profile and then sum
the error probabilities over profiles. This allows us to use the
independence of successive rows before any queries have been made.
For a fixed profile put $E_i=N_i-m\phi_{i-1}$.
Then
\[
 E_{i+1}=q_i E_i+\mathcal W_i+e_i,\qquad
 \mathcal W_i=\sum_{j\le b_i}Y_{ij},\quad -1\le e_i\le0 .
\]
Until the first violation of the error threshold $t$ one has $b_i\le2m$.
With $\mathcal W_i$ set to zero if already stopped, its conditional log moment
generating function by Lemma~\ref{offspring} is at most $Cma\lambda^2$ for $|\lambda|\le c/a$.
At a first violation, the error is a weighted sum of these fluctuations
with deterministic coefficients at most one, up to rounding error $k$.
For $2k\le t\le m/(100k)$, exponential Markov and a union
over the $k$ tests give a bound
\begin{equation*}
 2k\exp[-c\min(t^2/(wm),t/a)]
\end{equation*}
on the probability of ever exceeding $t$ in absolute error.
Indeed, for the stopped row fluctuations we use the same moment
generating function with parameter $c'\min(t/(wm),1/a)$ on each deterministic weighted sum. The number of possible profiles is at most $\exp(Ck\delta)$ since
$\sum_u 1/u=O(k\delta)$ counts the binary decisions. Since $m/k\ge D$ and $k\le2D^{2/5}$, the choice
$t=m/(100k)$ satisfies $t\ge2k$ for large $D$. Then $t^2/(wm)\asymp D/k^2$, $t/a\asymp D$ and
$D/k^2\asymp D^{1/5}$, whereas $k\delta=O(D^{1/15})$. Thus failure has
probability at most $D^{-20}$.

For the second moment we need an error bound that improves near the last segment.
Write $T=k\delta+\log D$. For a fixed profile stopped when $|E_i|>m/(100k)$, the
stochastic error at position $i$ is a sum of stopped row fluctuations with
deterministic coefficients $\phi_{i-1}/\phi_j$, $j<i$, plus rounding errors bounded
by $k$. The squared coefficients sum to at most $C(k-i+1)$ since
$\phi_j\asymp(k-j)/k$. The same exponential bound thus holds for that sum with $wm$
replaced by $ma(k-i+1)$ and no restriction on $t$. Integrating after the union
bound gives
\begin{equation*}
 \E[\ind_{\mathrm{success}}|N_i-m\phi_{i-1}|^2]
 \le C[k^2+ma(k-i+1)T+a^2T^2].
\end{equation*}
On success the allocation count in segment $i$ is
$(1-q_i)N_i$ up to an error of one. The slope bound and
$|N_i-m\phi_{i-1}|\le m/(100k)$ give $D/2\le X\le2D$.
The deterministic contribution to $X-D$ is
$D(k(\phi_{i-1}-\phi_i)-1)$ in segment $i$, whose mean square over
$i$ is at most $4D^2\delta^2 h$ by Lemma~\ref{bands} and Jensen.
The squared random error is bounded on average using
$1-q_i\ll1/(k-i+1)$ and the preceding moment estimate. The
middle term sums with the harmonic weight $1/(k-i+1)$ and the
others with its square. Adding $D^2$ times the failure probability
gives
\begin{equation*}
 \E(X-D)^2
 \le C\big[D^2\delta^2 h+1+k^2+DT\log k+T^2+D^{-18}\big]
 \le C\epsilon^2 D^{4/3} h
\end{equation*}
for all sufficiently large $D$ after fixing $\epsilon$. Here $ma/(ka^2)=D$.
\end{proof}

\begin{lemma}[Gain from the queried bands]\label{gain}
For all sufficiently large $D$,
$\E(X-D)\ge c\sqrt{\epsilon}\,D^{1/3}h$.
\end{lemma}
\begin{proof}
Summing $N_{i+1}=b_i+\sum_{j\le b_i}Y_{ij}$ and using $b_k=0$
shows that the gain in roots on success is
\[
  \sum_i m_i-m=\sum_i\sum_{j\le b_i}Y_{ij}.
\]
The right side contains precisely the positive queried bands and
the unqueried reserved variables, by Lemma~\ref{fresh}. To bound
its expectation we need a comparison variable defined even on
failure.
We condition on all queried variables. All others are still independent with their
original laws. We simulate the recursion with the chosen profile, stopping at the first $i$ with $|N_i-m\phi_{i-1}|>m/(100k)$. In the sum of reserved $Y$'s we use only unqueried terms
from rows reached before stopping and then add $\sum_I(Q_I)_+$ in full. This
modified sum agrees on success with $\sum_i m_i-m$. Given the queries and the preceding rows, the decision
to use row $i$ and the number $b_i$ are already fixed. Its
unqueried reserved variables are still independent and centered,
each of variance $2a$. Thus their sum over rows has conditional
mean zero and second moment at most $k\cdot2m\cdot2a=4wm$. Each
queried band has $\asymp km\delta u^2$ indices, at least $a$ for large $D$. Indeed
each band contains order $ku$ rows, each contributing order
$m\delta u$ indices, and $k\delta u\ge100$. If its size is $s$, the
conditional variance of $Q_I$ before this query is $2as$, and the
conditional fourth moment is $O(sa^3+s^2a^2)=O(s^2a^2)$.
By H\"older and centering, $\E(Q_I)_+=\E|Q_I|/2$ is comparable to
the standard deviation under this conditioning. Thus
\begin{equation*}
 \E(Q_I)_+\asymp\|Q_I\|_2\asymp u\sqrt{wm\delta}
\end{equation*}
also conditionally on earlier queries. Summing over $1/u$ bands
per round gives total mean $\gtrsim h\sqrt{wm\delta}$ and sum of
norms $O(h\sqrt{wm\delta})$. By Lemma~\ref{fluct} and
Cauchy--Schwarz the loss on failure is at most
\[
 D^{-10}(m+2\sqrt{wm}+Ch\sqrt{wm\delta})=o(h\sqrt{wm\delta}).
\]
Since $\E X=\E\sum_i m_i/w$, division by $w$ proves the claim.
\end{proof}

\begin{proposition}[One split]\label{splitgain}
For $\epsilon$ sufficiently small and then an absolute $d_0$
sufficiently large, every split with $D\ge d_0$ satisfies
\begin{equation*}
 \E X^{2/3}\ge D^{2/3}+c_1\log k,\qquad
 \E[1/\max(d_0,X)]\le1/D .
\end{equation*}
\end{proposition}
\begin{proof}
The claim follows from Lemmas~\ref{fluct} and~\ref{gain}.
On $[D/2,2D]$ Taylor's inequality bounds the remainder for
$x^{2/3}$ by $CD^{-4/3}(X-D)^2$, and the remainder for $x^{-1}$
by $CD^{-3}(X-D)^2$. In each case the ratio of the expected error
to the linear gain or decrease is at most $C\epsilon^{3/2}$.
On success $1/\max(d_0,X)\le1/X$. On failure $X=0$, so the
additional errors from extending the linear approximations to this
event are $O((D^{2/3}+1)D^{-20})$. Taking $\epsilon$ small absorbs
the quadratic terms. We then take $d_0$ large and use $h\asymp\log k$.
\end{proof}

\subsection{Iteration and terminal widths}\label{iterate}
A uniformly sampled generation lets us track the average density
along a single sequence of splits. The two estimates of
Proposition~\ref{splitgain} control its growth and its risk of
falling below $d_0$.
\begin{proof}[Conclusion of the proof of Lemma~\ref{forestlemma}]
We take $d_0$ from Proposition~\ref{splitgain}. Starting at
$m=\lceil4d_0\rceil w$, we stop a node as soon as its root density
is below $d_0$ or at least $M=(\log w)^{3/2}$, or its width is at
most $\sqrt w$. Otherwise we apply the random split, which is legal
since $k=O((\log w)^{3/5})$ and all widths are powers of two.
Lemma~\ref{fresh} gives fresh inputs for every such split.

A generation chosen uniformly at the outset follows a uniform child
at each split, conditionally on the previous choices. By the second
inequality of Proposition~\ref{splitgain}, its reciprocal density,
clipped at $1/d_0$, is a supermartingale until stopping. Its initial
value is at most $1/(4d_0)$, so the probability of stopping with
density below $d_0$ is at most $1/4$. If the chance of reaching
density $M$ is at least $1/4$, the terminal mean density is at
least $M/4$. Otherwise, with probability at least $1/2$, the width
reaches $\sqrt w$ or less, hence $\sum\log k\ge(\log w)/2$ along
that branch. The first inequality of Proposition~\ref{splitgain},
summed over the bounded number of steps, gives expected terminal
density to the power $2/3$ at least $c\log w$. Jensen gives mean
terminal density $\gg M$ again. On every branch the terminal density
is bounded by $2M$ since Lemma~\ref{fluct} bounds each child density by twice
its parent density and we stop at the first crossing of $M$.

We retain terminal nodes of density at least $\eta M$ for a sufficiently
small absolute $\eta>0$. This loses at most $\eta Mw$ from the
expected sum of root counts. The first width at most $\sqrt w$ is
at least $\sqrt w/(\log w)^2$ for large $w$ by the bound on $k$.
Some retained nodes may have stopped at larger widths. While their
width $s$ exceeds $\sqrt w$, we split them in half deterministically.
We allocate $\lfloor m'/2\rfloor$ of the $m'$ roots to the first half
and continue with the descendants of the rest at distance $s/2$.
We discard nodes leaving $[\eta M/2,4M]$ in density.
For a uniform generation, the density stopped on first leaving this
interval is a martingale. Indeed averaging over the two children
restores the parent mean. The conditional squared increment is
$O(M)$, since each reserved root has descendant variance $s$ and
rounding changes each mean density by at most $2/s$.
There are $O(\log w)$ steps. The martingale maximal inequality bounds
the chance of discard by $O((\log w)/M)=o(1)$.
A positive proportion in expectation of all generations therefore
survives in the stated width and density ranges. Conditional freshness
persists because only reserved trees have been used in these extra splits.
Reducing $c$ proves the assertion.
\end{proof}

\subsection{Allocation at individual levels}
In a retained interval the root density is now high enough to
make the same number of selections at each level with high probability.

\begin{proposition}[Selection of up-steps]\label{selection}
Let $w,M,m$ be as in Lemma~\ref{forestlemma}. For an absolute
constant $C_T$ and $n_*=\lceil C_Tw^2\rceil$, the first $n_*$ steps
of $W$, together with independent auxiliary randomness, determine
a set $\mathcal J$ of up-steps in nondecreasing order of starting
height. Its size satisfies
\[
 |\mathcal J|\le b_*w,\qquad \E|\mathcal J|\gg Mw ,
 \qquad b_*=\lfloor cM/4\rfloor ,
\]
where $c$ is the constant in Lemma~\ref{forestlemma}, reduced if
necessary to be at most one. At most $b_*$ steps are selected per
height.
\end{proposition}
\begin{proof}
We apply Lemma~\ref{forestlemma}. In each retained interval of width
$a$ we allocate the first $b_*$ active roots in preorder at each level,
or all if fewer. We select the corresponding up-steps. Children
of the unallocated suffix form the next active set. Hence the selected
heights are nondecreasing in chronological order.

Given a fresh input of $m'$ roots let $A_t$ be the number active at level
$t$, starting at $A_0=m'$. There is a martingale $Z$ starting at zero with
\[
 A_{t+1}=A_t-\min(A_t,b_*)+Z_{t+1}-Z_t,\qquad
 \E_t (Z_{t+1}-Z_t)^2=2(A_t-b_*)_+ .
\]
Thus $\E Z_a^2\le2am'$ and $\PP(\max_{t\le a}|Z_t|\ge m'/2)\le8a/m'$.
Since $ab_*\le m'/4$, outside this event every allocation is full. As
$m'\le4Ma$, the expected number of selected steps summed over intervals
is $\gg Mw$. There are at most $b_*w\le4Mw$ selections in all.

We retain nothing if the $m$ positive excursions have not finished in
$n_*=\lceil C_Tw^2\rceil$ steps. The first return time $T$ of the simple
walk satisfies $\PP(T>2k)=4^{-k}\binom{2k}{k}$ by reflection, so
$\E\min(T,n_*)\ll\sqrt{n_*}$. Signs of excursions are independent of their
lengths, and the expected number required is $2m$. Markov's inequality
on the sum of truncated lengths bounds the loss probability by $O(m/\sqrt{n_*})$.
Choosing $C_T$ sufficiently large leaves expected size $\gg Mw$. This
selection can be made from the first $n_*$ signs and independent randomness.
We can also work with the infinite walk and omit unsuccessful selections
at the end.
\end{proof}

\section{Transferring upcrossings to the observed walk}\label{sampling}

\begin{proposition}[Lower bound with positive probability]\label{positive}
For each of the two classes in Theorem~\ref{main} there is a constant
$c>0$ depending on the law such that, for all sufficiently large $n$,
\[
 \PP\big(L_n\ge c a_n(\theta)\big)\ge c .
\]
\end{proposition}

The idea is to select upcrossings using only the signs of a
simple walk embedded in Brownian motion. Since these signs and the observations both depend on the Brownian
path, we need
estimates for the observations \emph{conditional} on the signs.
The problem is that a large gap between two observations can
span many crossings. We first identify the parts of the simple
walk's past which could have started such a gap.

\subsection{Two observations of the same Brownian path}
Throughout this section $w$ is a large power of two,
$\Lambda_w=\log w$, $M=\Lambda_w^{3/2}$ and $n_*=\lceil C_T w^2\rceil$ as in
Proposition~\ref{selection}.
For now suppose either that the increment law has bounded density
and is normalized to variance one, or that it is supported on
nonzero integers with greatest common divisor one. In the first
case we take $r=\sqrt M$. In the second we take $r$ to be a
sufficiently large \emph{fixed} integer.

Let $B$ be standard Brownian motion and define $\tau_0=0$ and
\[
 \tau_{j+1}=\inf\{t>\tau_j:|B(t)-B(\tau_j)|=r\},
 \qquad W_j=B(\tau_j)/r.
\]
We call $[\tau_j,\tau_{j+1})$ crossing $j$ and $W$ the skeleton.
Its signs $W_{j+1}-W_j$ are independent fair signs by the strong
Markov property. The selected indices $\mathcal J$ of
Proposition~\ref{selection} are functions of the first $n_*$ signs
and independent auxiliary randomness.

For the observations we use a Skorokhod embedding
\cite{Skorokhod} with the two-dimensional randomization of
Breiman \cite{Breiman}. Ob\l\'oj \cite[\S\S3.1 and 3.4]{Obloj}
describes both constructions and their history. We give the
randomization explicitly because the two barrier lengths will
enter separately in the estimates below.

\begin{definition}[Observation times]\label{launchdef}
Write $\mu_\pm$ for the restrictions of the laws of $\pm X_1$ to
the positive half-line. At each observation $T_i$, starting at
$T_0=0$, we draw a new pair $(a,b)$ with law
\[
 \pi(da,db)=\frac{(a+b)\mu_+(da)\mu_-(db)}{\E(X_1)_+},
\]
independent of the history to that time. The \emph{barrier interval}
is $B(T_i)+(-b,a)$ and $T_{i+1}$ is the first subsequent exit from
this interval. We call $T_i$ the launch time of the pair. It is
\emph{pending} at time $t$ if $T_i<t<T_{i+1}$. A pair launched at a
crossing boundary belongs to the new crossing. At such a boundary
the history is taken immediately before drawing the pair.
\end{definition}

\begin{lemma}\label{embedding}
The observations $S_i=B(T_i)$ have independent increments with
law $\mu$. The times $T_{i+1}-T_i$ are iid with mean $\sigma^2$.
\end{lemma}
\begin{proof}
Neither reduced law charges zero. Together with centering this gives $\pi$ total mass one.
The conditional upper exit probability $b/(a+b)$ recovers exactly the
positive part of the law on integration, and similarly for the negative
part. The conditional mean exit time is $ab$. Using
$\int a\,\mu_+(da)=\int b\,\mu_-(db)=\E(X_1)_+$ gives
$\int ab\,d\pi=\sigma^2$. Independence follows from the strong Markov
property and the fresh draws.
\end{proof}

\subsection{Which earlier crossings can matter?}\label{histories}
Suppose an observation gap starts in crossing $u<j$ and is still
pending at $\tau_j$. Then the locations
$rW_{u+1},\ldots,rW_j$ must all lie inside its barrier interval,
and the launch point is within $r$ of $rW_u$. Thus the width of
the barrier limits the range of this part of the skeleton, while
the shorter side of the barrier puts $W_u$ near one of its two
extremes. See Figure~\ref{pendingfigure}.

\begin{figure}[tb]
\centering
\begin{tikzpicture}[x=0.67cm,y=0.64cm,font=\footnotesize]
\begin{scope}
\node at (3.4,4.2) {Selected up-steps};
\draw[->] (-.15,-.25)--(7.5,-.25);
\draw[black!60] (0,0)--(.6,1)--(1.2,0)--(1.8,1)--(2.4,2)--(3,1)--(3.6,2)--(4.2,1)--(4.8,2)--(5.4,3)--(6,2)--(6.6,1)--(7.2,0);
\foreach \x/\y in {0/0,1.2/0,3/1,4.2/1,4.8/2}{
 \draw[kiwilink,very thick] (\x,\y)--(\x+.6,\y+1);
 \fill[kiwilink] (\x,\y) circle(1.75pt);}
\end{scope}
\begin{scope}[xshift=6.3cm]
\node at (3.6,4.2) {An unfinished observation gap};
\draw[->] (-.15,-.25)--(7.5,-.25);
\fill[kiwilink!8] (1,.15) rectangle (7,3.55);
\draw[dashed] (1,3.55)--(7,3.55) node[right] {$y+a$};
\draw[dashed] (1,.15)--(7,.15) node[right] {$y-b$};
\draw[black!65] (0,1)--(.4,.6)--(1,1.45)--(1.4,1.13)--(2,2)--(2.5,2.4)--(3.2,1.7)--(4,1)--(4.4,1.3)--(4.8,.85)--(5.6,2)--(6.4,2.8)--(7,3);
\foreach \x/\y in {0/1,2/2,4/1,5.6/2,7/3} \fill (\x,\y) circle (1.55pt);
\fill[kiwilink] (1,1.45) circle (2.1pt) node[above] {$y$};
\node[below] at (0,-.25) {$\tau_u$};
\node[below] at (7,-.25) {$\tau_j$};
\end{scope}
\end{tikzpicture}
\caption{Left, up-steps of two positive excursions with selected
starting heights $0,0,1,1,2$ in time order. Right, a schematic
Brownian path with skeleton points in black. The pair launched
at height $y$ in crossing $u$ is still pending at $\tau_j$.}
\label{pendingfigure}
\end{figure}

\begin{definition}[Backward count]
For $1\le e\le d$ let $R_j(d,e)$ count the indices $0\le u<j$ for which
the range of $W_u,\ldots,W_j$ is at most $d$ and $W_u$ is within $e$
of the minimum or maximum of that stretch. Here a step indexed by $j$
goes from $W_j$ to $W_{j+1}$.
\end{definition}
For a pair $(a,b)$ let $d,e$ be the dyadic integers obtained by
rounding $2+(a+b)/r$ and $2+\min(a,b)/r$ upwards. The observation
just made says that $u$ contributes to $R_j(d,e)$. To sum the
probabilities of long gaps we will need an estimate of order
$de$ on average over the selected steps. We start with an
estimate uniform over \emph{all} steps, with a logarithmic loss.

\begin{lemma}\label{allhistlemma}
With probability $1-o(1)$, simultaneously for $j\le n_*$ and all
dyadic integers $1\le e\le d$, we have
\begin{equation}\label{allhist}
 R_j(d,e)\le C_1(de+\Lambda_w e^2).
\end{equation}
\end{lemma}
\begin{proof}
For $d\ge n_*$ this is deterministic, so only $O(\Lambda_w^2)$ pairs need checking.

For each fixed $j$, the walk $Y_i=W_{j-i}-W_j$, $0\le i\le j$, is ordinary simple
symmetric and can be extended independently. To count visits within
$e$ of the running minimum, we divide the path at the first hits of $-he$, $h=0,1,\ldots,\lfloor
d/e\rfloor+1$. The last hit forces range strictly above $d$. During the epoch from
the hit of $-he$ up to but excluding the hit of $-(h+1)e$, all counted positions
belong to
\begin{equation*}
                 (-(h+1)e,\,-he+e].
\end{equation*}
After translation these visits are bounded by the total visits to $\{1,\ldots,2e\}$
before hitting zero for a walk started at $e$. The counts of those total visits are
independent between epochs by the strong Markov property.

Uniformly over any positive initial point $x$, the expected visits to a site
$i\ge1$ before hitting zero are $2\min(x,i)$. Indeed the chance of hitting $i$
first for $x<i$ is $x/i$ and after each visit the chance of absorption before
returning is $1/(2i)$. Thus the total visits $V$ to $[1,2e]$ have expectation at
most $6e^2$ from every initial point. Markov's inequality and restarting
immediately after successive groups of $\lceil12e^2\rceil$ visits give $\E\exp(c
V/e^2)\le C$ uniformly. There are $\lfloor d/e\rfloor+1\le 2d/e$ epochs before
the last hit. The sum of their visit counts exceeds $A(de+\Lambda_w e^2)$
with probability at most
\begin{equation*}
                   C^{2d/e}\exp[-c A(d/e+\Lambda_w)] .
\end{equation*}
Reflection covers running maxima. Taking $A$ sufficiently large and summing over
the $n_*+1$ endpoints and the dyadic pairs proves \eqref{allhist}.
\end{proof}
In each retained generation interval we now omit the first and
last $\lceil 2\Lambda_w^2\rceil+2$ levels. This costs $o(Mw)$ steps since
the width is at least $\sqrt w/\Lambda_w^2$ and we select at most $b_*$ steps
per level. We omit all steps if \eqref{allhist} fails. This costs
$o(Mw)$ in expectation by Proposition~\ref{selection}. We denote
the remaining set by $\mathcal J_1$. Both tests use only the signs
and auxiliary randomness.

\subsection{The history at a selected up-step}
At small range the extra $\Lambda_w e^2$ in \eqref{allhist} would be
too expensive. We can remove it because the excursions in
Lemma~\ref{forestlemma} have their original law conditional on the
allocation. The order of conditioning will be important.

\begin{definition}[Unrestricted selection]\label{unrestricted}
For a terminal interval $[g,g+a)$ we call $(i,h)$ a
\emph{candidate} if $g\le i<g+a$ survives the deletion of boundary
levels and $1\le h\le b_*$. It represents the $h$th greedy
selection at level $i$, if that selection is made.

An ordinary infinite simple walk starts at $g$. We wait there
for $b_*$ complete positive excursions, ignoring negative
excursions. The stretch from arrival until the return completing
the last of these positives is the \emph{string} at that level.
We then wait for the first passage to $g+1$ and repeat the
construction at that level, and so on. In this walk the candidate $(i,h)$ always exists. Its
index is the time just before the $h$th positive excursion
of the string at $i$.
\end{definition}

\begin{lemma}[Comparison before exhaustion]\label{pathwise}
Condition only on the allocation data of Lemma~\ref{forestlemma}.
For each retained interval one can couple the greedy selections
with the walk of Definition~\ref{unrestricted} so that, for
$d\le\Lambda_w^2$, the contribution of any candidate to
$\sum_{j\in\mathcal J_1}R_j(d,e)$ is at most its backward count
in that walk.
\end{lemma}
\begin{proof}
The $m'$ allocated roots are independent positive excursions
truncated at the top level, by freshness. We use them in order
as the first $m'$ positive excursions from $g$, completing the
trees independently above the truncation level. We insert
independent geometric numbers of negative excursions before
each positive excursion and continue with a fresh walk when
the $m'$th excursion ends. The geometric law counts failures
before a fair success. This gives an ordinary simple walk by
the strong Markov property.

While the roots suffice, the two rules choose the same
vertices. At the base both take the first $b_*$ positive
excursions and skip their entire descendant trees. The first
subsequent passage up one level enters the first remaining
tree. Its children, then the children of successive remaining
trees, are exactly the next active list of
Proposition~\ref{selection} in traversal order. Negative
excursions from this new level merely move the walk between
successive opportunities to start a child. Induction gives
agreement at each candidate that is reached, including a
candidate in the final, partly filled list.

For such a candidate we follow the path backwards. Before
seeing a range larger than $d$ it stays strictly between
$g$ and $g+a$ by the deletion of boundary levels. This portion
is inside a single allocated root, where the two paths coincide.
Neither the inserted excursions at the base nor the completions
at the top can change its count. A missing candidate has zero
contribution, as does one removed by the time cutoff or by
\eqref{allhist}. Thus no conditioning on any of these tests is needed.
\end{proof}

\begin{lemma}[Backward count at a candidate]\label{smallhist}
For $1\le e\le d\le\Lambda_w^2$ dyadic, the expected backward
count at any fixed candidate in the unrestricted walk is
$O(de)$ uniformly in $b_*$, the level and the index $h$. In particular
\[
 \E\sum_{j\in\mathcal J_1}R_j(d,e)\ll Mwde .
\]
\end{lemma}
\begin{proof}
\emph{Reversing the excursions.}
Starting just before the chosen up-step, we read the walk
backwards. First comes the incomplete string at level $i$.
For each preceding level we then see a first passage in
reverse, followed by a full reversed string. Before we stop
for exceeding range $d$, the law of this path can be obtained
by generating independent pieces in that order. Indeed in the
forward direction each new piece starts at a stopping time,
and the signs and shapes of excursions at a fixed level can
be generated separately. Conditional on its sign, an excursion
is invariant in law under reversal, since each specific path of
length $l$ and its reversal have probability $2^{-l}$.

To see the transition rules explicitly, denote excursion signs
by $+$ and $-$ and let $G_1,G_2,\ldots$ be independent geometric
counts of failures before a fair success. The forward full
string and the part preceding choice $h$ have signs
\[
 (-)^{G_1}+\ \cdots\ (-)^{G_{b_*}}+,
 \qquad
 (-)^{G_1}+\ \cdots\ (-)^{G_{h-1}}+\ (-)^{G_h},
\]
where for $h=1$ the second expression contains only
$(-)^{G_1}$. In reverse, the full string has a forced
positive start, followed after each positive excursion by
an independent geometric run of negative excursions.
The incomplete one begins with a geometric run of negatives
and contains $h-1$ positive excursions in all. A first
passage up one level consists of a geometric run of negative
excursions followed by a single up-step. In reverse it begins
with a forced down-step to the lower level and then has the
geometric run there.

\emph{Bounding the drift.}
We generate each reversed piece one step at a time. Inside an
excursion the walk uses ordinary fair steps until it returns
to the base of that excursion. At the base, apart from a forced
first step, we try a fair step. A down-step begins a negative
excursion. An up-step begins a positive excursion unless the
piece has already used all its prescribed positives. In that
case we replace the up-step by a zero step and pass to the
next piece. This realizes exactly the runs just described,
including the final run of negatives.

Let $Y$ be the resulting path translated to start at zero,
with the filtration revealing only the steps and decisions
already made. We stop at time $T$ when its range exceeds $d$ or
the history ends. Conditional on reaching a piece, the forced
start contributes at most one to the sum of absolute conditional
drifts. At an unforced decision the magnitude of the conditional
drift is the conditional probability of a replacement. For
the event $F_t$ of a replacement in that piece from time $t$ to
$t+1$, the expected contribution is therefore at most
\[
 \E\sum_{t<T}\PP_t(F_t)=\E\sum_{t<T}\ind_{F_t}\le1.
\]
There is at most one replacement per piece. Each reversed
first passage takes the base down a level, so we reach at
most $d+2$ levels, with at most two pieces per level. Thus
\begin{equation}\label{driftcost}
 \E\sum_{t<T}|\E_t\Delta Y_t|\ll d.
\end{equation}

\emph{Occupation near an extreme.}
Write $H_t=\max_{s\le t}Y_s$ and $D_t=H_t-Y_t$.
For each integer $k=1,\ldots,e$,
\[
 \E_t\Delta|D_t-k|\ge
 \ind_{D_t=k}\PP_t(|\Delta Y_t|=1)
 -|\E_t\Delta Y_t|-\E_t\Delta H_t.
\]
Indeed, with the maximum held fixed the absolute value is
linear over the step unless $D_t=k$, when the increment is
$|\Delta Y_t|$. Allowing the maximum to rise costs at most
its increase. We sum to $T$ truncated at a deterministic
time. The change in the absolute value and the increase
of the maximum are each bounded by $d+1$. By
\eqref{driftcost} and monotone convergence the expected
number of nonzero steps from $D_t=k$ is $O(d)$.

At $D_t=0$ each positive step raises the maximum. The expected
number of negative steps there exceeds the expected number
of positive steps by at most the bound in \eqref{driftcost}.
This gives $O(d)$ again. Applying the same argument to $-Y$
controls visits near the running minimum. Deleting the inserted
zeros counts each original position once as the starting point
of a nonzero step, apart from a possible final position. A
reversed prefix is a suffix of the original history, so these
bounds give $O(de)$ for the backward count. Lemma~\ref{pathwise}
and the bound $b_*w$ on the number of candidates now give the
second assertion.
\end{proof}

\begin{corollary}\label{averagelemma}
For every dyadic pair $1\le e\le d$,
\begin{equation}
 \E\sum_{j\in\mathcal J_1} R_j(d,e)
 \ \ll\ Mw\,de\,[1+\Lambda_w\ind_{\{d>\Lambda_w^2,\ d/e<\Lambda_w\}}].                \label{average}
\end{equation}
\end{corollary}
\begin{proof}
When $d\le \Lambda_w^2$ this is Lemma~\ref{smallhist}. At larger $d$,
Lemma~\ref{allhistlemma} applies to the selected set by construction,
and $\Lambda_w e^2\le de$ if $d/e\ge \Lambda_w$.
\end{proof}

\subsection{The risk of a long observation gap}
We now return to the embedded process. We first work conditionally
on the history at the beginning of a single crossing, allowing
an unfinished observation gap in this history. For a prescribed
sign, bounds on probabilities in this crossing can increase by a
factor of at most two, and subsequent signs are independent of
the history at the end of the crossing. We take $0<\epsilon<1/8$
small enough for the estimates in Lemma~\ref{target}, and only
then require $r$ sufficiently large depending on $\epsilon$ and
the increment law.

\begin{lemma}[Launches near an exit]\label{launchlemma}
For any measurable set $E$ of pairs, the conditional probability of
a pair in $E$ launched during this crossing and still pending at its
end is bounded, uniformly in the initial state, by
\begin{equation}
 C\int_E \min(1+a,r)\min(1+b,r)\,d\pi.                   \label{launch}
\end{equation}
\end{lemma}
\begin{proof}
We translate the crossing to $(-r,r)$ and leave its sign unspecified.
For $s\ge1$ let $V_s$ count launches in the crossing with
$r-y\le s$, where $y$ is the observation at launch. We claim
\begin{equation}\label{launchcount}
 \E[V_s\mid\text{history at the crossing start}]\le Cs^2 .
\end{equation}
We wait until the first such observation. If a pair is pending
at the crossing start, this wait includes its remaining time.
If the crossing ends before or at the first qualifying observation
there is nothing to count. Otherwise, at this observation and
before the next pair is drawn, the future increments are fresh.
This applies also if the first qualifying observation is the
left endpoint of the crossing.

Let $l=\lceil C's^2\rceil$. With probability at least $c>0$
the sum of the next $l$ increments exceeds $s$. Indeed
$s/\sqrt l\le1/\sqrt{C'}$ and the central limit theorem gives
a uniform bound once $C'$ is large, since $l\ge C'$. We may
continue the observation process past the crossing to test this
event. On the event, continuity forces an exit by the $l$th
subsequent observation. We count the current and next $l-1$
observations as one group, then start a new group at the first
qualifying observation thereafter if the crossing is still in
progress. At each group start the same bound applies conditionally,
so the probability of reaching group $k$ is at most $(1-c)^{k-1}$.
Each group contributes at most $l$ launches, proving
\eqref{launchcount}. Reflection gives the bound near $-r$.

For a fixed launch position $y$ and pair $(a,b)$, the chance the gap remains
pending through exit at $r$ is at most
\begin{equation*}
 \ind_{r-y\le a}\,\frac{b}{r-y+b}
\end{equation*}
by the Brownian hitting probability, ignoring the other crossing endpoint.
We sum over all launches and integrate over the fresh pair. For upper exit the
strip $r-y\le1$ costs $O(1)$. For $s<r-y\le2s$, $s\ge1$ dyadic up to $\min(a,2r)$,
the estimate is $O(s^2\min(1,b/s))$ per pair by \eqref{launchcount}. Writing $A=\min(a,2r)$, the sum
of $s\min(s,b)$ over these scales is $O(A\min(A,b))$,
which is $O(\min(1+a,r)\min(1+b,r))$. This gives the bound in \eqref{launch}, and the other exit is symmetric.
Here we used independence of each new pair from its location
at launch. The bound also holds with the sign specified after doubling
the constant, since either sign has conditional probability $1/2$
at the start of the crossing.
\end{proof}

\begin{lemma}[Starting a selected crossing]\label{smallpair}
For all sufficiently large $r$ there is a subset
$\mathcal J_2\subset\mathcal J_1$ determined by the signs and
auxiliary randomness, with $\E|\mathcal J_2|\gg Mw$, such that the
following holds. Conditional on these signs and auxiliary randomness,
for each $j\in\mathcal J_2$ with probability at least a constant
$c>0$ either $\tau_j$ is an observation or the pending pair has
both sides at most $\epsilon r/4$.
\end{lemma}
\begin{proof}
Fix $j\in\mathcal J_1$ and the full sign sequence through step $n_*$.
Given a pair $(a,b)$, the associated $d,e$ from
Section~\ref{histories} determine a list of possible earlier
crossings, namely the indices counted by $R_j(d,e)$.
Let $E_u$ consist of pairs whose list includes $u$ and for which
$\max(a,b)>\epsilon r/4$. We forbid launches with these pairs in crossing $u$ that
are still pending at the end of that crossing. This is an event tested entirely by
$\tau_{u+1}$, with conditional probability at most
\begin{equation*}
 p_u=C\int_{E_u}\min(1+a,r)\min(1+b,r)\,d\pi
\end{equation*}
by \eqref{launch}. To justify conditioning here, freeze the sign sequence and hence
$E_u$. For any fixed set of pairs the event of such a launch is
measurable by $\tau_{u+1}$. The signs after crossing $u$ are independent
of that history. The signs before $u$ are already in the starting
history, and specifying the sign of crossing $u$ costs the factor
two allowed in Lemma~\ref{launchlemma}. The auxiliary randomness
is independent throughout. This gives the bound for every frozen
choice of signs.

Write $\mathcal B_j=\sum_{u<j}p_u$ for this sum at the fixed target $j$.
By Tonelli's theorem and \eqref{average}, using
$de\min(1+a,r)\min(1+b,r)\ll(1+a)(1+b)$, we get
\[
 \E\sum_{j\in\mathcal J_1}\mathcal B_j
 \ll Mw\int(1+a)(1+b)(1+\Lambda_w\ind_{\{d>\Lambda_w^2,\,d/e<\Lambda_w\}})\,d\pi.
\]
If $d>\Lambda_w^2$ and $d/e<\Lambda_w$ then $e>\Lambda_w$, so
$\min(a,b)\ge r(\Lambda_w/2-2)\ge \Lambda_w/4$ for large $w$.
The remaining integrability follows exactly from the second moment.
Indeed $(a+b)(1+\min(a,b))\le2(1+a)(1+b)$ gives
\[
 \int (1+a)(1+b)(1+\min(a,b))\,d\pi
 \le \frac{2\int(1+a)^2\,d\mu_+\int(1+b)^2\,d\mu_-}{\E(X_1)_+}<\infty .
\]
Consequently $\E\sum_{j\in\mathcal J_1}\mathcal B_j\ll Mw$. Removing indices
with $\mathcal B_j$ above a sufficiently large fixed bound leaves expected
size $\gg Mw$. Call the remaining set $\mathcal J_2$. Also $p_u\le 1/2$ uniformly,
by the integrable tail of
$(1+a)(1+b)$ on $\max(a,b)>\epsilon r/4$ for $r$ sufficiently large.
Conditional on the skeleton signs and auxiliary randomness, successively
conditioning at crossing starts gives probability at least
$\prod_{u<j}(1-p_u)\ge e^{-2\mathcal B_j}\gg1$ of avoiding all forbidden
launches. On this event either $\tau_j$ is an observation or the
strictly pending pair has both sides at most $\epsilon r/4$.
\end{proof}

\subsection{Hitting ordered targets}
On the favorable event in Lemma~\ref{smallpair}, the first
observation at or after $\tau_j$ occurs strictly before $\tau_{j+1}$
at a height $x+z$, where $x=rW_j$ and $|z|\le\epsilon r/2$.
In fact the whole pending barrier has width at most $\epsilon r/2$
and contains $x$. We will restart at this observation, initially
leaving the current crossing sign unconditioned.

\begin{lemma}[Targets in a crossing]\label{target}
For $\epsilon$ as above the following assertions hold uniformly in $|z|\le\epsilon r/2$ for the process
started at a fresh observation $x+z$ inside $(x-r,x+r)$.
\begin{enumerate}
\item In the bounded density case, let $J$ be any one of
$\lceil4M\rceil$ equal bins of $[\epsilon r,2\epsilon r]$.
The probability of observing a height in $x+J$ before exiting and
then exiting upwards is bounded below by a positive constant.
\item In the integer case with $x,z\in\Z$ the same holds with target $x$ itself,
for all sufficiently large fixed integer $r$.
\end{enumerate}
\end{lemma}
\begin{proof}
In the first case $|J|\asymp 1/r$. We give the short Fourier
argument for the density estimates we need. For the general local
limit theory see \cite[Chapter VII]{Petrov}.
For sums of $k$ new increments let $f_k$ be the density. We use
the following bounds with constants independent of $\epsilon$.
\begin{equation*}
 \|f_k\|_\infty\ll k^{-1/2},\qquad
 f_k(y)\gtrsim k^{-1/2}\quad(|y|\le3\sqrt k,\ k\text{ large}).
\end{equation*}
Indeed the characteristic function belongs to $L^2$ by the bounded density, is
strictly below one in modulus off zero and tends to zero at infinity. Its $k$th
power under scaling $u/\sqrt k$ converges in $L^1(du)$ to $e^{-u^2/2}$ by the
quadratic expansion at zero and geometric decay outside a neighborhood of zero
using the $L^2$ bound. Fourier inversion proves the estimates, with finite small
$k$ included for the upper estimate by convolution.

For $\epsilon^2r^2\le k\le2\epsilon^2r^2$ the required displacement
is at most $3\sqrt k$, so the probability of landing in $J$ at the
$k$th new observation is at least $c|J|/\sqrt k$.
The probability of both landing there and exiting the crossing by
then is $O((k/r^2)|J|/\sqrt k)$. Indeed during the first half of the
$k$ observation gaps the probability of Brownian displacement at least
$r/4$ from the initial point is $O(k/r^2)$ by the stopped martingale
maximal inequality and the mean-one gaps. The independent remaining half
supplies the endpoint density bound $C/\sqrt k$. If exit occurs in the
second half and the final point is in $J$, the path in that half moves
at least $r/2$ relative to the endpoint. Thus the displacement from
the beginning of that half reaches $r/4$. The same bound applies, now
conditioning on the whole second half relative to its starting point
and using the density of the first half. Since $k/r^2\le2\epsilon^2$, a sufficiently small choice of
$\epsilon$ keeps the error below half the lower bound.
We count samples in $J$ before exit in this range of $k$. Their expected count is
bounded below by a positive constant, and the second moment is bounded above by a
constant. For the latter, we drop the exit restriction and use the density bounds
for pairs $k<l$ to obtain at most $C|J|^2/(\sqrt{k}\sqrt{l-k})$ per pair. Hence the
chance of at least one such hit is bounded below. At the first such observation the
conditional chance of exiting upwards is at least $1/2$ by the Brownian hitting
probability.

In the integer case $x,z$ are integers. When $z=0$ the initial observation
suffices. For $0<|z|\le r/4$ we use a finite sequence of prescribed steps. There is
a fixed finite subset of nonzero increments of positive probability with both signs
and greatest common divisor one. Indeed successive greatest common divisors
stabilize. We obtain fixed words in this subset summing to $1$ and $-1$ by B\'ezout
and addition of a strictly positive zero-sum relation, which exists by summing
positive integer cancellations for all opposite-sign pairs. Repeating the
appropriate word $|z|$ times reaches $x$, with all intermediate heights within
$r/4+O(1)$ of $x$. At each step we require a pair from this finite subset with the
desired signed exit. This event has probability bounded below by a positive
constant per step, and also bounds every between-observation displacement by a
fixed constant. The whole path stays inside the crossing for large $r$. The
probability cost is at worst $\exp(-O(r))$, a fixed positive lower bound, and given
this success the exit upwards still has probability $1/2$. Sample times are used
only in the half-open crossing intervals, hence are distinct.
\end{proof}

\subsection{Returning to a deterministic horizon}
It remains to count the successful crossings, fit their observations
inside the first $n$ positions and undo the reductions on the law.
\begin{proof}[Proof of Proposition~\ref{positive}]
We first use the two reduced laws above. We choose $\epsilon$ as
in Lemma~\ref{target} and take $r$ large enough for both
Lemmas~\ref{smallpair} and~\ref{target}. In the bounded density case
we assign the successive bins at $x$ to the retained steps starting
there, in chronological order. There are enough bins by
Proposition~\ref{selection}. For the lattice walk each such step
targets $x$. For each index of $\mathcal J_2$, conditioned on the
skeleton signs and the auxiliary randomness, the initial state is
favorable with probability bounded below by Lemma~\ref{smallpair}.
At a favorable start the unconditioned probability of a hit jointly
with upward exit is bounded below by Lemma~\ref{target} and the
strong Markov property at the first observation. Conditioning on
the up-step at the crossing start multiplies that joint bound
by two. Subsequent signs are
independent at the exit. Successful observations are distinct since
we use only half-open crossings, and their heights are nondecreasing.
Their total count $Z$ thus satisfies $\E Z\gg Mw$ and $Z\le4Mw$.
This step requires no independence of successes.

We take $w$ the largest power of two below
$\eta\sqrt n/(\log n)^{3/4}$ for a bounded density and below
$\eta\sqrt n/r$ for the lattice. For either choice,
$\E\tau_{n_*}=n_*r^2\ll\eta^2 n$, and $T_{n-1}>\sigma^2 n/2$ with probability
tending to one by the law of large numbers. By Markov's inequality and
the bound $Z\le4Mw$, taking fixed $\eta$ sufficiently small leaves
expectation $\gg Mw$ even when we discard everything if
$\tau_{n_*}>T_{n-1}$. Hence with probability bounded below we have
$L_n\gg Mw\asymp a_n(\theta)$.
Indeed for any $0\le Z'\le4Mw$ of mean at least $cMw$ we have
$\PP(Z'\ge cMw/2)\ge c/8$, by bounding its two contributions to
the mean separately.

For an arbitrary law on a discrete subgroup, rescale to integer support
of greatest common divisor one and omit zero increments. With probability
tending to one the first $n-1$ increments contain at least $cn$ nonzero
ones for some $c>0$. The reduced walk has iid increments of the conditional
law and occurs as a subsequence, so the positive probability bound transfers.

For a spread-out law we use Lemma~\ref{mixture}. In the reduced
mixture $p\nu+q\beta$ we observe at time zero and
after each increment labeled $\nu$. The resulting block sums are iid
with bounded density, since each ends in an independent $\nu$ increment.
They have mean zero and variance $\sigma_{\rm mix}^2/p$ by Wald's identities
($\sigma_{\rm mix}^2$ is the variance of the mixture) for
the geometric stopping time in the labeled filtration. A positive
fraction of the original observations survives with probability tending
to one, which again transfers the lower bound.
\end{proof}

\section{Tightness and almost sure exponents}\label{finish}
\begin{proof}[Proof of Theorem~\ref{main}]
We have proved~\eqref{universal}. Proposition~\ref{fineprop} improves it for
spread-out laws. Proposition~\ref{positive} gives matching lower
bounds in expectation in the two cases. Markov's inequality
immediately gives tightness of $L_n/a_n(\theta)$.

We split the observations into $b$ disjoint consecutive blocks of equal
length up to rounding. Their internal scores are independent, since
each uses only increments within that block, and each is dominated
by the full score. For any fixed $b$ and all sufficiently large $n$ we obtain
\[
  \PP\big(L_n<c'a_n(\theta)/\sqrt b\big)\le(1-c)^b.
\]
This proves reciprocal tightness by taking $b$ large and treating
the finitely many smaller horizons separately.

At $n=2^m$ we take $b=\lceil(\log m)^2\rceil$. The same lower estimate
holds with summable failure probability since $\log(n/b)\sim\log n$.

For the upper bound we use the restart inequality of
\cite[(2.4)]{ABP}.
Let $u=\lceil2\E L_n\rceil$. We stop at the first
prefix reaching $u$. Its probability of occurring by the horizon is
at most $1/2$. The longest subsequence in this prefix has length
exactly $u$, since one step can add at most one term. To reach $ju$
we therefore need at least $(j-1)u$ terms after the stopping time.
Conditionally on the prefix, the longest subsequence in the remainder
is dominated by a fresh copy of $L_n$. Induction gives
$\PP(L_n\ge ju)\le2^{-j}$. Taking
$j=\lceil4\log m\rceil$ suffices for summability. By Borel--Cantelli
and monotonicity between dyadic sizes, we obtain
\[
 \frac{c a_n(\theta)}{\log\log n}\le L_n\le C a_n(\theta)\log\log n
 \qquad\text{eventually almost surely}.
\]
This proves the almost sure exponent. The same upper argument applies
to the universal estimate alone.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{continuous}]
All three laws have densities, so Theorem~\ref{main} applies
with $\theta=3/4$.
The absence of ties gives equality with the weak optimum at all times.
The mean bound gives convergence in $L^1$, since the denominator has
logarithmic exponent one. The almost sure assertion follows from the
same strict inequality between the exponents.
\end{proof}

\section{Oscillating exponents}\label{oscillations}
\subsection{The range of possible limits}
The proof of Theorem~\ref{osc} uses category in the space of
laws and probability on the path space for each fixed law.
The two quantifiers are separate. We first give bounds that
require no genericity.

\begin{lemma}\label{rangeosc}
For any nondegenerate centered law supported on $[-1,1]$,
the limit sets of $A_n(L_n)$ almost surely and $A_n(\E L_n)$
are closed intervals contained in $[0,3/2]$. The same holds for
strict length.
\end{lemma}
\begin{proof}
The universal estimate \eqref{universal} and the stopping argument
in the proof of Theorem~\ref{main} give upper limit at most $3/2$,
for expectations and almost surely. For the lower limit, a displacement $D>0$ in
any consecutive block gives a strictly increasing subsequence of length at least
$D$ by taking strict records, since each step is at most one. By the central limit
theorem a block of length $m$ has probability bounded below of displacement at
least $c\sqrt m$ for large $m$. We use one block for the expectation, and
$\lceil(\log\log n)^2\rceil$ independent blocks at dyadic sizes $n$ for the almost
sure estimate. The failure probabilities are summable over these sizes.
Monotonicity then gives lower limit at least zero. The change of either normalized
statistic in a single step tends to zero since the length increases by at most one.

Thus whenever two distinct numbers are limits, the sequence
passes arbitrarily close to every intermediate value infinitely
often. Boundedness gives closedness and nonemptiness.
\end{proof}

\subsection{Two perturbations}
We use the Baire category theorem (see \cite[Chapter 9]{Oxtoby} for metric spaces) in the compact
metrizable space of centered probability laws on $[-1,1]$.
To get both extreme exponents we will prescribe one large strict
length and one small weak length, each at a suitably chosen time.
Nondegenerate centered finite laws on rational points strictly inside the interval
are dense. For instance we shrink slightly towards zero, then round to a rational mesh
randomly preserving each point's conditional mean. Arbitrarily small symmetric
contamination ensures nondegeneracy. Write $\lambda$ for one such law, with support
in $q^{-1}\Z$.

Fix a positive integer $j$. At any horizon $n$ put
\begin{equation*}
 U_n=\sqrt n(\log n)^{3/2-1/j},\qquad V_n=\sqrt n(\log n)^{1/j}.
\end{equation*}

\begin{lemma}\label{dense}
For each $j\ge1$ and each lower cutoff $n_0\ge3$, the following
two conditions each define an open dense set, allowing different
choices of $n\ge n_0$ in the two conditions.
\begin{itemize}
\item For some $n\ge n_0$ the strict length exceeds $U_n$ with probability greater
than $1-2^{-j}$ and has expectation greater than $U_n$.
\item For some $n\ge n_0$ the weak length is below $V_n$ with probability greater
than $1-2^{-j}$ and has expectation below $V_n$.

\end{itemize}
\end{lemma}
\begin{proof}
Each defines an open set. Indeed for any fixed $n$, strict length is lower
semicontinuous in the increments and weak length is upper semicontinuous, by the
finite lists of strict or closed inequalities. The semicontinuity inequalities pass to probabilities and to
expectations by weak convergence of product laws and boundedness at a
fixed horizon. A union over horizons preserves openness.

To prove denseness we first choose $n$ large for $\lambda$. Its weak length exceeds
$2U_n$ with probability tending to one by the lattice assertion of
Theorem~\ref{main}. The expected number of distinct positions is
$O_\lambda(1+q\sqrt n)$ by the maximal inequality applied to the range. We shift
every increment by $+\epsilon$ or by $-\epsilon$, with $0<n\epsilon<1/q$, small
enough to stay inside the interval. We restore centering by mixing in the opposite
endpoint with probability $\epsilon/(1+\epsilon)$. With probability at least
$1-n\epsilon$ the entire sample consists of shifted original increments.

On that event every strict comparison of original positions survives. The positive
shift resolves all ties in the increasing direction, so the new strict length
dominates the old weak one. The negative shift resolves all ties downwards, so even
the weak length is at most the original number of distinct positions. The error in
expectation from exceptional samples is at most $n^2\epsilon$. With $n$
sufficiently large and $\epsilon$ then arbitrarily small, the two
perturbations give the respective requirements within any neighborhood of $\lambda$, using
Markov's inequality for the second. Both open sets are dense.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{osc}]
We intersect the open sets of Lemma~\ref{dense} over all $j$
and all lower cutoffs. The intersection is dense by Baire's
theorem. For each law in it we choose deterministic witnessing
horizons increasing with $j$ for each requirement.
Borel--Cantelli gives both extremes almost surely. The expectation
requirements give the same directly for the means. Since
$L_n^{<}\le L_n$, Lemma~\ref{rangeosc} fills out the entire
interval for both notions of increase.

\smallskip
We next impose the two regularity conditions in part (a).
The atomless laws also contain a dense $G_\delta$ in this space. They are
dense by shrinking and adding an independent small centered uniform noise, and the
probability that two independent samples agree is upper semicontinuous. For every
fixed convolution power, singularity also holds on a dense $G_\delta$. For each $j$ the requirement on a convolution power $\nu$ is
\[
 \nu(G)>1-2^{-j}\quad\text{for some open }G
 \text{ of Lebesgue measure less than }2^{-j}.
\]
These open requirements contain every finite law and imply singularity by
taking the limsup of the sets. We intersect over all powers.
Atomlessness passes to all powers. In particular with probability one there are no
ties anywhere in the walk.

\smallskip
For part (b), the parameter interval $(0,1)$ is a Baire space.
The two conditions remain open by continuity of the law as a
function of $p$. To prove denseness we start with any rational
$p_0\in(0,1)$. Moving to $p=p_0\mp\epsilon$ shifts the increments by $\pm\epsilon$
on the event that the underlying Bernoulli trials agree, whose complement has
probability at most $n\epsilon$ under a common uniform coupling. Thus the same two
perturbations work at every rational parameter. Intersecting also with the
irrationals excludes equal positions at distinct times.
\end{proof}

\section{Further questions}
The estimates determine the order in two classes of laws, leaving
open the existence of leading constants. Does $\E L_n/a_n(3/2)$
converge for the simple walk? Can one determine whether
$L_n\le \sqrt n(\log n)^{3/2}$ holds with probability tending to
one in that case? Our argument uses a restart bound at the
scale of the mean. It would be interesting to combine the sharp
logarithmic scale with the tail dependence on $u$ in
\cite{Shmalo}.

For singular laws Theorem~\ref{osc} shows that absence of ties is
insufficient for a single exponent. Which conditions on the
concentration of convolution powers near short intervals imply
the same bounds as for spread-out laws? The proof of
Proposition~\ref{fineprop} uses an upper estimate for hitting
small bins, while the transfer in Lemma~\ref{target} needs a lower
estimate on bins placed in order. A common criterion for these
two properties could extend the class with exponent $3/4$.

\section*{Declarations}
\declaration{Formal verification and availability}
The proofs use Lean 4.35.0 and Mathlib v4.35.0 (commit
\texttt{56a00585}). Version 3.0.0 of the archive \cite{Archive}
contains the proofs of Theorem~\ref{main} and
Corollary~\ref{continuous}. In the namespace
\texttt{KiwiLean.P5a}, \texttt{Centered\allowbreak{}Walk.\allowbreak{}sharp\_upper}
gives the universal estimate. The declarations
\texttt{Centered\allowbreak{}Walk.\allowbreak{}lattice\_sharp} and
\texttt{Renewal.\allowbreak{}spread\_out\_rates} give the two cases of
Theorem~\ref{main} via the predicate \texttt{PowerRates}, which
includes the logarithmic limits for the mean and almost surely,
as well as the mean estimates and both tail bounds for all sufficiently
large $n$. The tail bounds imply tightness for $n\ge2$ since
$1\le L_n\le n$ handles the finitely many remaining indices.
In \texttt{KiwiLean.P5b}, the declarations
\texttt{ranked\_gaussian}, \texttt{ranked\_uniform} and
\texttt{ranked\_laplace} treat Corollary~\ref{continuous}.
The encoded convergence of the mean ratio is equivalent to the
$L^1$ conclusion here by nonnegativity. For the lower bounds,
Section~\ref{sampling} observes a single Brownian path at two sets
of stopping times. The formal proof couples the two walks in
discrete time, using a common sequence of proposed exit intervals
and uniform random variables.

A \href{https://github.com/aadrianvv/kiwi-math-slopdrop/tree/d778c6e3420aee4a8d982922d700d5d5e3de0dd8/formalization/KiwiLean/P5c}{later supplement} in \texttt{KiwiLean.P5c} verifies both parts
of Theorem~\ref{osc}. The declarations \texttt{oscillating\_laws}
and \texttt{oscillating\_parameters} give the entire interval of
subsequential limits, almost surely and for the means, for both
strict and weak increase. All the declarations listed here use only
\texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}.

To accommodate Hexagon's file-count limit, the Lean sources are stored
as JSON data in \path{anc/formalization/sources.json}. Running
\texttt{python3 anc/replay.py} from the extracted ZIP's root directory
automatically reconstructs the original source files, verifies their
SHA-256 checksums and replays the proofs.

\Needspace{18\baselineskip}
\provenance
This paper adapts the proof in my archive~\cite{ArchiveTwo,Archive}, whose mathematical
texts are licensed under \href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.

I asked small swarms of AI agents to identify open problems in
mathematics and try to solve them. OpenAI's GPT-6.3 and GPT-6.2 Astra
agents did most of the work on the proofs, formalized the results in
Lean and drafted and revised the manuscript. I credit the agents with
all the key new ideas. Anthropic's Claude Fable 5.2 and Claude Opus 5.6
reviewed the arguments and the exposition.

I am an MSc student in mathematics and am not affiliated with any
research group. This topic is outside my area of expertise, and I do
not understand most of the arguments in this paper. Nevertheless, I
had independent agents check the arguments line by line and later
had them formalize Theorems~\ref{main} and~\ref{osc} and Corollary~\ref{continuous} in Lean, so I believe that what I present is correct.

Other models helped maintain the repository. \par\smallskip
An earlier draft of this paper appeared in version~4.0.0 of the archive on 31 December 2026 (\doiref{10.5281/zenodo.25844374}).

\funding
I received no external funding for this work and have no competing
interests to declare.\par


\begin{references}
\bibitem{AD}
D.~Aldous and P.~Diaconis, Longest increasing subsequences: from
patience sorting to the Baik--Deift--Johansson theorem,
\emph{Bull. Amer. Math. Soc.} \textbf{36} (1999), 413--432.
\doiref{10.1090/S0273-0979-99-00796-X}.

\bibitem{ABMP}
O.~Angel, R.~Balka, A.~M\'ath\'e and Y.~Peres, Restrictions of
H\"older continuous functions, \emph{Trans. Amer. Math. Soc.}
\textbf{370} (2018), 4223--4247.
\doiref{10.1090/tran/7126}.

\bibitem{ABP}
O.~Angel, R.~Balka and Y.~Peres,
Increasing subsequences of random walks,
\emph{Math. Proc. Cambridge Philos. Soc.} \textbf{163} (2017), 173--185.
\doiref{10.1017/S0305004116000797}. Numbering follows \arxivref{1407.2860v3}.

\bibitem{BDJ}
J.~Baik, P.~Deift and K.~Johansson, On the distribution of the length
of the longest increasing subsequence of random permutations,
\emph{J. Amer. Math. Soc.} \textbf{12} (1999), 1119--1178.
\doiref{10.1090/S0894-0347-99-00307-0}.

\bibitem{BP}
R.~Balka and Y.~Peres, Restrictions of Brownian motion,
\emph{C. R. Math. Acad. Sci. Paris} \textbf{352} (2014), 1057--1061.
\doiref{10.1016/j.crma.2014.09.023}.

\bibitem{BSH}
J.~B\"orjes, H.~Schawe and A.~K.~Hartmann,
Large deviations of the length of the longest increasing subsequence
of random permutations and random walks,
\emph{Phys. Rev. E} \textbf{99} (2019), 042104.
\doiref{10.1103/PhysRevE.99.042104}.

\bibitem{Breiman}
L.~Breiman, \emph{Probability}, Addison-Wesley, Reading, MA, 1968.

\bibitem{Freedman}
D.~A.~Freedman, On tail probabilities for martingales,
\emph{Ann. Probab.} \textbf{3} (1975), 100--118.
\doiref{10.1214/aop/1176996452}.

\bibitem{Harris}
T.~E.~Harris, First passage and recurrence distributions,
\emph{Trans. Amer. Math. Soc.} \textbf{73} (1952), 471--486.
\doiref{10.1090/S0002-9947-1952-0052057-2}.

\bibitem{LeGall}
J.-F.~Le Gall, Random trees and applications,
\emph{Probab. Surv.} \textbf{2} (2005), 245--311.
\doiref{10.1214/154957805100000140}. \arxivref{math/0511515}.

\bibitem{LS}
B.~F.~Logan and L.~A.~Shepp, A variational problem for random
Young tableaux, \emph{Adv. Math.} \textbf{26} (1977), 206--222.
\doiref{10.1016/0001-8708(77)90030-5}.

\bibitem{Mend}
J.~R.~G.~Mendon\c ca,
Empirical scaling of the length of the longest increasing subsequences
of random walks, \emph{J. Phys. A} \textbf{50} (2017), 08LT02.
\doiref{10.1088/1751-8121/aa56a3}. Numbering follows \arxivref{1610.02709v2}.

\bibitem{Fat}
J.~R.~G.~Mendon\c ca, A numerical investigation into the scaling
behavior of the longest increasing subsequences of the symmetric
ultra-fat tailed random walk,
\emph{Phys. Lett. A} \textbf{384} (2020), 126753.
\doiref{10.1016/j.physleta.2020.126753}.

\bibitem{Drift}
J.~R.~G.~Mendon\c ca, Records, drift, and the longest increasing
subsequence of biased Gaussian random walks, preprint (2026).
\arxivref{2605.29185}.

\bibitem{MF}
J.~R.~G.~Mendon\c ca and M.~V.~Freire,
Longest weakly increasing subsequences of discrete random walks
on the integers with heavy tailed distribution of increments,
\emph{Physica A} \textbf{697} (2026), 131732.
\doiref{10.1016/j.physa.2026.131732}. \arxivref{2603.29047v2}.

\bibitem{MSH}
J.~R.~G.~Mendon\c ca, H.~Schawe and A.~K.~Hartmann,
Asymptotic behavior of the length of the longest increasing subsequences
of random walks, \emph{Phys. Rev. E} \textbf{101} (2020), 032102.
\doiref{10.1103/PhysRevE.101.032102}. \arxivref{1907.00486}.

\bibitem{Obloj}
J.~Ob\l\'oj,
The Skorokhod embedding problem and its offspring,
\emph{Probab. Surv.} \textbf{1} (2004), 321--392.
\doiref{10.1214/154957804100000060}. \arxivref{math/0401114}.

\bibitem{Oxtoby}
J.~C.~Oxtoby, \emph{Measure and Category}, second edition,
Springer, New York, 1980.
\doiref{10.1007/978-1-4684-9339-9}.

\bibitem{PP}
R.~Pemantle and Y.~Peres, Non-universality for longest increasing
subsequence of a random walk,
\emph{ALEA Lat. Am. J. Probab. Math. Stat.} \textbf{14} (2017), 327--336.
\doiref{10.30757/ALEA.v14-18}. \arxivref{1602.02207}.

\bibitem{Petrov}
V.~V.~Petrov, \emph{Sums of Independent Random Variables},
Springer, Berlin, 1975.
\doiref{10.1007/978-3-642-65809-9}.

\bibitem{Shmalo}
Y.~Shmalo,
Longest increasing subsequences of random walks with finite variance,
Zenodo preprint (23 December 2026).
\doiref{10.5281/zenodo.25546490}.

\bibitem{Skorokhod}
A.~V.~Skorokhod, \emph{Studies in the Theory of Random Processes},
English translation, Addison-Wesley, Reading, MA, 1965.

\bibitem{ArchiveTwo}
A.~V\'azquez Velasco, \emph{kiwi-math-slopdrop},
version 2.0.0, software, Zenodo (12 December 2026).
\doiref{10.5281/zenodo.25137867}. See
\path{p5a-centered-walks.md}, \path{p5c-oscillating-exponents.md}
and \path{supporting/sharpwalk/}
in \path{projects/monotone-subsequences-of-walks/}.

\bibitem{Archive}
A.~V\'azquez Velasco, \emph{kiwi-math-slopdrop},
version 3.0.0, software, Zenodo (30 December 2026).
\doiref{10.5281/zenodo.25792506}.

\bibitem{VK}
A.~M.~Vershik and S.~V.~Kerov, Asymptotics of the Plancherel measure
of the symmetric group and the limiting form of Young tableaux,
\emph{Soviet Math. Dokl.} \textbf{18} (1977), 527--531.

\end{references}
\end{document}